\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{fancyvrb}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareUnicodeCharacter{2115}{$\mathbb{N}$}
\DeclareUnicodeCharacter{2124}{$\mathbb{Z}$}
\DeclareUnicodeCharacter{00D7}{$\times$}
\DeclareUnicodeCharacter{2200}{$\forall$}
\DeclareUnicodeCharacter{2211}{$\sum$}
\DeclareUnicodeCharacter{2208}{$\in$}
\DeclareUnicodeCharacter{2227}{$\wedge$}
\DeclareUnicodeCharacter{2228}{$\vee$}
\DeclareUnicodeCharacter{2203}{$\exists$}
\DeclareUnicodeCharacter{2192}{$\to$}
\DeclareUnicodeCharacter{2264}{$\le$}
\DeclareUnicodeCharacter{2260}{$\neq$}
\DeclareUnicodeCharacter{27E8}{$\langle$}
\DeclareUnicodeCharacter{27E9}{$\rangle$}
\DeclareUnicodeCharacter{2223}{$\mid$}
\DeclareUnicodeCharacter{00AC}{$\neg$}
\newcommand{\LeaperAxioms}{\texttt{[propext, Classical.choice, Quot.sound]}}
\newcommand{\REPOSTATUS}{commit \texttt{e5d9b58}}

\begin{document}
\title{Counting tours of Beluhov's projection graphs for $\alpha=3$, $\alpha=4$ and $\alpha=5$}
\hypersetup{pdftitle={Counting tours of Beluhov's projection graphs for alpha=3, alpha=4 and alpha=5},
  pdfauthor={Yufeng Liu}}
\author{Yufeng Liu\\
Hokkaido University\\
ORCID \texttt{0009-0006-8032-7848}}
\date{Version 6, 19 December 2026}
\maketitle

\begin{abstract}
Let $0<a<b$ be coprime integers, put $d=b-a$ and
$r=a\bmod d$, and suppose that $\alpha=\lfloor b/d\rfloor\in\{3,4,5\}$ and
$d>2$. Then $a=(\alpha-1)d+r$ and $b=\alpha d+r$, and we count the
Hamiltonian cycles, as edge sets, of Beluhov's projection graph
$\Pi(a,b,n)$ on $\{0,\ldots,n-1\}$ with $n=2\alpha b-d$, whose edges join
vertices at distance $a$ or $b$. Writing $d-r=qr+t$ with
$0\le t<r$, we show that the number of tours is
$g_\alpha(q+1)^t\,g_\alpha(q)^{r-t}$, where the chain weights are
$g_3(0)=1$, $g_3(1)=3$, $g_3(h+2)=4g_3(h+1)+6g_3(h)$ (the numbers
$1,3,18,90,468,\ldots$) for $\alpha=3$,
$g_4(0)=1$, $g_4(1)=1$,
$g_4(2)=28$, $g_4(h+3)=7g_4(h+2)+23g_4(h+1)-20g_4(h)$ (the numbers
$1,1,28,199,2017,\ldots$) for $\alpha=4$, and
$g_5(0)=1$, $g_5(1)=5$, $g_5(2)=325$,
$g_5(h+3)=26g_5(h+2)+225g_5(h+1)-350g_5(h)$ (the numbers
$1,5,325,9225,\ldots$) for $\alpha=5$. For $\alpha=3$ and $2r>d$ this
is $3^{d-r}$; for $\alpha=4$ and $2r>d$ it is $1$; for $\alpha=5$ and
$2r>d$ it is $5^{d-r}$. Beluhov's
Conjecture~3 concerns unique tours for even $\alpha$ and $r>d/2$; here we
count tours for $\alpha=3$ and $\alpha=5$, and for the even quotient
$\alpha=4$, in each
case for every admissible $r$. The proofs are formalized in Lean~4.
\end{abstract}

\section{Introduction}\label{setup:intro}

All intervals in this note are integer intervals, so $[0,n)$ means
$\{0,\ldots,n-1\}$. For coprime positive integers $a<b$, the projection
graph $\Pi(a,b,n)$ of Beluhov~\cite{beluhov} has vertex set $[0,n)$,
two vertices being adjacent when their difference in absolute value is
$a$ or $b$. A \emph{tour} is a Hamiltonian cycle counted as an
undirected edge set: neither a starting vertex nor an orientation is
distinguished.

Beluhov~\cite[Section~10]{beluhov} asked when a particular construction
gives the only tour. We quote his Conjecture~3 (p.~28) as
in~\cite{conj3note}: the symbol $\alpha$ is lost in the text extraction
of the arXiv version, so we restore it, and we read the factor $\alpha$
in the order $2\alpha b-d$ from the construction paragraph on the same
page.
\begin{quote}
Conjecture 3. Suppose that $2a>b$. Let $d=b-a$ and
$\alpha=\lfloor b/d\rfloor$. Suppose, furthermore, that $\alpha$ is
even and that $a\bmod d=b\bmod d>d/2$. Then the projection graph
$(a,b,2\alpha b-d)$ admits a unique tour.
\end{quote}
Version~3 of~\cite{conj3note} proves this conjecture. For even $\alpha$
there is also a count: for $\alpha=2$ and $2r<d$, where $r=a\bmod d$,
the number of tours is a product of Fibonacci
numbers~\cite{countnote}, the analog of the theorem below with the
Fibonacci numbers replaced by the sequence $g_3$. We count tours for every
admissible $r$ at $\alpha=3$, the first odd quotient in the range $2a>b$;
we also count tours for every admissible $r$ at $\alpha=4$, the next
even quotient, and at $\alpha=5$, the next odd quotient. The $\alpha=3$ count is proved in
Sections~\ref{setup:cols}--\ref{glue:sec} and Section~\ref{back:count};
Section~\ref{a4:sec} proves the $\alpha=4$ count, listing exactly what
changes in the proof, and Section~\ref{a5:sec} proves the $\alpha=5$
count in the same way.

Unless otherwise indicated, $d>2$, $a<b$ are coprime, $d=b-a$ and $r=a\bmod d$. The hypothesis
$\lfloor b/d\rfloor=3$ then means, by division with remainder, that
\begin{equation}\label{setup:params}
 a=2d+r,\qquad b=3d+r,\qquad n=2\alpha b-d=6b-d=3(a+b)+2d ,
\end{equation}
and coprimality gives $0<r<d$ and $\gcd(r,d)=1$. Write
$d-r=qr+t$ with $0\le t<r$. The chain weights are
\begin{equation}\label{setup:g3}
 g_3(0)=1,\qquad g_3(1)=3,\qquad
 g_3(h+2)=4g_3(h+1)+6g_3(h)\quad(h\ge0).
\end{equation}
\begin{theorem}[Main theorem]\label{setup:main}
Let $0<a<b$ be coprime integers with $\alpha=\lfloor b/d\rfloor=3$,
where $d=b-a>2$, and put $r=a\bmod d$, $d-r=qr+t$ with $0\le t<r$.
Then the projection graph $\Pi(a,b,n)$ with $n=6b-d$ has exactly
\[
 g_3(q+1)^t\,g_3(q)^{r-t}
\]
tours. In particular, if $2r>d$, then $q=0$, $t=d-r$ and there are
$3^{d-r}$ tours.
\end{theorem}

(Lean: \texttt{tour\_count\_a3}; see Section~\ref{back:lean}.)
For example, $(a,b)=(7,10)$ gives $r=1$, $q=2$, $t=0$ and hence
$18$ tours. Table~\ref{back:table} gives further examples.

For $\alpha=4$ the hypothesis $\lfloor b/d\rfloor=4$ means, by division
with remainder, that $a=3d+r$, $b=4d+r$ and $n=2\alpha b-d=8b-d$, with
$0<r<d$ and $\gcd(r,d)=1$ as before. The chain weights are
\begin{equation}\label{setup:g4}
 g_4(0)=1,\qquad g_4(1)=1,\qquad g_4(2)=28,\qquad
 g_4(h+3)=7g_4(h+2)+23g_4(h+1)-20g_4(h)\quad(h\ge0).
\end{equation}
That is, $1,1,28,199,2017,\ldots$.
\begin{theorem}[Main theorem for $\alpha=4$]\label{setup:main4}
Let $0<a<b$ be coprime integers with $\alpha=\lfloor b/d\rfloor=4$,
where $d=b-a>2$, and put $r=a\bmod d$, $d-r=qr+t$ with $0\le t<r$.
Then the projection graph $\Pi(a,b,n)$ with $n=8b-d$ has exactly
\[
 g_4(q+1)^t\,g_4(q)^{r-t}
\]
tours. In particular, if $2r>d$, then $q=0$, $t=d-r$ and there is
exactly $1$ tour, as Conjecture~3 predicts for even $\alpha$.
\end{theorem}

(Lean: \texttt{tour\_count\_a4}; see Section~\ref{back:lean}.)
For example, $(a,b)=(10,13)$ gives $d=3$, $r=1$, $q=2$, $t=0$ and hence
$28$ tours. Section~\ref{back:checks} gives further examples.

For $\alpha=5$ the hypothesis $\lfloor b/d\rfloor=5$ means, by division
with remainder, that $a=4d+r$, $b=5d+r$ and $n=2\alpha b-d=10b-d$, with
$0<r<d$ and $\gcd(r,d)=1$ as before. The chain weights are
\begin{equation}\label{setup:g5}
 g_5(0)=1,\quad g_5(1)=5,\quad g_5(2)=325,\quad
 g_5(h+3)=26g_5(h+2)+225g_5(h+1)-350g_5(h)\quad(h\ge0).
\end{equation}
That is, $1,5,325,9225,\ldots$.
\begin{theorem}[Main theorem for $\alpha=5$]\label{setup:main5}
Let $0<a<b$ be coprime integers with $\alpha=\lfloor b/d\rfloor=5$,
where $d=b-a>2$, and put $r=a\bmod d$, $d-r=qr+t$ with $0\le t<r$.
Then the projection graph $\Pi(a,b,n)$ with $n=10b-d$ has exactly
\[
 g_5(q+1)^t\,g_5(q)^{r-t}
\]
tours. In particular, if $2r>d$, then $q=0$, $t=d-r$ and there are
$5^{d-r}$ tours.
\end{theorem}

(Lean: \texttt{tour\_count\_a5}; see Section~\ref{back:lean}.)
The hypothesis $d>2$ is needed: for $d=1$ there are $26$ tours and for
$d=2$ there are $9$ tours (for $d=2$ the formula would give $5$).
For example, $(a,b)=(13,16)$ gives $d=3$, $r=1$, $q=2$, $t=0$ and hence
$325$ tours. Section~\ref{back:checks} gives further examples.

A \emph{$2$-factor} is a spanning subgraph of degree two at every vertex.
\begin{remark}\label{setup:roadmap}
The proof occupies the rest of the note. Section~\ref{setup:cols} cuts
the vertex set into columns, reduces every edge to a level equation and
splits the walk through the residues modulo $d$ into segments and
chains. The following sections build the letter model on the segments,
prove that tours correspond bijectively to legal words, exclude the
ghost $2$-factors and multiply the transfer matrices along the chains.
Section~\ref{a4:sec} then treats the case $\alpha=4$: it keeps this
argument and lists what changes, namely the columns and walk, the
segment step lists, the shifted cut, the return table and ghost lemma,
the $35$ letters and their masks, the four port types with their
compatibility, and the $3\times3$ transfer matrix behind the chain
weights $g_4$. Section~\ref{a5:sec} treats the case $\alpha=5$ in the
same way: it keeps the argument for $\alpha=4$ and lists what changes,
namely the columns and walk, the segment step lists, the shifted cut,
the return table and ghost lemma, the $126$ letters and their masks,
the four port types with their compatibility, and the $3\times3$
transfer matrix behind the chain weights $g_5$.
Version~3 adds the case $\alpha=4$ (Section~\ref{a4:sec}), with its Lean
formalization; the $\alpha=3$ part (Sections~2--4 and Section~\ref{back:count})
is unchanged except for the title, abstract, introduction, this roadmap
and cross-references affected by the inserted section. Version~4
clarifies the presentation of Section~\ref{a4:sec} after an external
language review; the results are unchanged. Version~5 adds the case
$\alpha=5$ (Section~\ref{a5:sec}), with its Lean formalization; the
earlier sections are unchanged except for the title, abstract,
introduction, this roadmap, cross-references affected by the
inserted section, and the new $\alpha=5$ material in the
computational-checks and Lean sections. Version~6 clarifies the
presentation of Section~\ref{a5:sec} after an external language
review; the results are unchanged.
\end{remark}

\section{Columns and segments}\label{setup:cols}

Let $H=a+b=5d+2r$ and $n=6b-d$. By \eqref{setup:params}
\begin{equation}\label{setup:Hn}
 n=6(3d+r)-d=17d+6r=3(5d+2r)+2d=3H+2d .
\end{equation}

\subsection{Columns}\label{setup:subcols}

Every vertex $v\in[0,n)$ is written uniquely as $v=u+Hi$ with
$0\le u<H$; the pair $(u,i)$ is the \emph{column coordinate} of $v$
(Lean: \texttt{w3\_coord}). We call $u$ the \emph{column} and $i$ the
\emph{level} of $v$. By \eqref{setup:Hn} the allowed levels at column
$u$ are those with $u+Hi<n$, and the \emph{height} of $u$ is
\begin{equation}\label{setup:height}
 w(u)=4 \text{ if } u<2d,\qquad w(u)=3 \text{ if } 2d\le u<H ,
\end{equation}
that is, the number of levels $i$ with $u+Hi<n$ (Lean:
\texttt{w3\_height}: $u+Hi<6(3d+r)-d$ holds exactly for $i<4$ when
$u<2d$ and exactly for $i<3$ otherwise).

\subsection{The step and the orientation of edges}\label{setup:substep}

From a vertex $v=u+Hi$ the edge of length $a=2d+r$ leads to $v+a$, and
the edge of length $b=3d+r$ leads to $v-b$ (and back, for the endpoint
$v+a$ and $v-b$ respectively). Since $u+a<H$ exactly when $u<b$, both
moves arrive at the same column
\begin{equation}\label{setup:T}
 T(u)=(u+a)\bmod H = \begin{cases} u+a,&u<b,\\ u-b,&u\ge b.\end{cases}
\end{equation}
(Lean: \texttt{w3\_next}.) Put $c(u)=[b\le u]$. In levels, the $+a$
move leads from level $i$ of $u$ to level $i+c(u)$ of $T(u)$, and the
$-b$ move to level $i+c(u)-1$ of $T(u)$; one discards the targets whose
level is negative or at least $w(T(u))$ (Lean: \texttt{w3\_add},
\texttt{w3\_sub}). Since $-b=a-H$ and vertices at distances $a$ and $b$
are distinct, every undirected edge is recorded exactly once in this
way: for adjacent vertices $v,w$ there is exactly one of the two orders
and exactly one direction $s\in\{0,1\}$ with $v+a=w$ (for $s=0$) or
$w+b=v$ (for $s=1$) (Lean: \texttt{w3\_orient}). We fix this
orientation once and for all and call $s=0$ the $+a$ direction and
$s=1$ the $-b$ direction.

As $\gcd(a,H)=\gcd(2d+r,5d+2r)=\gcd(2d+r,d)=1$, the map $T$ is a
single cycle on the $H$ columns. For a fixed direction $s$, the target
level minus the source level is $c(u)-s$. Both levels must also lie
within their respective column heights. For $0\le u<H$
define the \emph{specification}
\begin{equation}\label{setup:spec}
 \operatorname{spec}(u)=\bigl(w(u),\,w(T(u)),\,c(u)\bigr),
\end{equation}
the source height, the target height and the carry (Lean:
\texttt{w3SpecAt}). Then $c(u)=1$ exactly on the last $2d+r$ columns,
so $w(u)=3$ whenever $c(u)=1$. The levels along an edge are governed by
the following lemma.

\begin{lemma}[Levels along an edge]\label{setup:layer}
Let $0<r<d$, $0\le u<H$ and $0\le i<w(u)$, $0\le j<w(T(u))$, and let
$\operatorname{spec}(u)=(w,w',c)$. Then the $s$-edge of the graph that
starts at $u+Hi$ ends at $T(u)+Hj$ if and only if
\[
 s<2,\qquad i+c=j+s .
\]
\end{lemma}
This follows by substituting $v=u+Hi$ in the two moves above.
\noindent(Lean: \texttt{w3\_layer}, where $c(u)$ is written
$[3d+r\le u]$; the two conditions agree because $b=3d+r$.)

\subsection{The first return and the residue orbit}\label{setup:subreturn}

The arithmetic object behind everything is the walk $u\mapsto T(u)$
started at $0\le x<d$. The first eight columns of this walk, computed
in the integers and reduced modulo $H$, are
\begin{equation}\label{setup:walk}
\begin{aligned}
(u_0,u_1,u_2,u_3)&=(x,x+2d+r,x+4d+2r,x+d+r),\\
(u_4,u_5)&=(x+3d+2r,x+r),\\
(u_6,u_7)&=(x+2d+2r,x+r-d)\quad(x+r\ge d).
\end{aligned}
\end{equation}
\begin{lemma}[First return]\label{setup:return}
Let $0\le x<d$ and let $L=5$ if $x+r<d$ and $L=7$ otherwise. Then
$d\le u_k$ for $0<k<L$ and $u_L=(x+r)\bmod d<d$.
\end{lemma}

\noindent(Lean: \texttt{w3\_first}; the explicit values are
\texttt{w3Col\_vals}.) All intermediate columns lie in $[d,H)$, so the
walk returns to $[0,d)$ for the first time after $5$ or $7$ steps.

The \emph{return map} $R(x)=(x+r)\bmod d$ sends $[0,d)$ to itself.
Since $\gcd(r,d)=1$, it is a single cycle:

\begin{lemma}[Residue orbit]\label{setup:orbit}
Let $0<r<d$, $\gcd(r,d)=1$ and $0\le x<d$. Then there is exactly one
$k<d$ with $kr\bmod d=x$.
\end{lemma}

Indeed, multiplication by $r$ is invertible modulo $d$.
\noindent(Lean: \texttt{w3\_orbit}.)

\subsection{Segments}\label{setup:subseg}

For $x\in[0,d)$ the \emph{segment of $x$} is the list
$u_0(x),\ldots,u_{L-1}(x)$ of source columns of the walk started at
$x$, with $L=5$ or $7$ as in Lemma~\ref{setup:return}. We call a
segment an \emph{S segment} when $x<N:=d-r$ and a \emph{B segment} when
$x\ge N$; thus S segments have five source columns and B segments have
seven. The segments taken over all $x$ concatenate to the walk through
all $H$ columns, and the number of source columns is $5N+7r=H$: each
column occurs exactly once as the source of a segment.

\begin{lemma}[Source columns]\label{setup:sources}
Let $0<r<d$ and $0\le u<H$. Then there is exactly one pair $(x,k)$
with $x<d$, $k<L(x)$ and $u_k(x)=u$.
\end{lemma}

\noindent(Lean: \texttt{w3\_sources}, with the count
\texttt{w3\_sources\_count}.) The explicit values \eqref{setup:walk}
give the specifications of all steps. For $x<N$ the step list of the
segment is
\[
(4,3,0),\ (3,3,0),\ (3,4,1),\ (4,3,0),\ (3,4,1),
\]
and for $x\ge N$ it is
\[
(4,3,0),\ (3,3,0),\ (3,3,1),\ (3,3,0),\ (3,4,1),\ (4,3,0),\ (3,4,1).
\]
These are the two lists \texttt{w3Steps false} and \texttt{w3Steps
true} of the formalization, and the $k$-th entry is the specification
of the $k$-th source column (Lean: \texttt{w3Steps\_false\_nth},
\texttt{w3Steps\_true\_nth}). For example, the first entry of the
five-step list is $(4,\cdot,0)$ because $x<d<2d$, and its second entry
has source height $3$ because $u_1=x+2d+r\ge2d$.

Write $P_x=x+b$ for the \emph{cut} preceding $x$. The last source
of the segment of $x$ is $P_{R(x)}$. Moving each final source to the
front of the next segment gives a partition into shifted segments:
$x+b,\,u_0(x),\ldots,u_{L-2}(x)$, and its step list is $(3,4,1)$
followed by the step list of the segment with the last entry dropped,
that is \texttt{w3Shift false} and \texttt{w3Shift true} in the
formalization.

\begin{lemma}[Template]\label{setup:template}
Let $0<r<d$, $0\le x<d$ and let $f$ be the column list of the segment
of $x$, shifted or not. Then every column of $f$ lies in $[0,H)$, for
every position $k$ of the list the specification of the $k$-th entry is
$\operatorname{spec}(f_k)$ and $f_{k+1}=(f_k+a)\bmod H$, and the
column $f_L$ one step past the list is the first column of the segment
of the same kind starting at index $R(x)$.
\end{lemma}

\noindent(Lean: \texttt{w3\_template}; the column values are
\texttt{w3Col\_vals} and \texttt{w3Cut\_vals}, the specification lookup
is \texttt{w3\_spec\_lookup}, and the agreement with \texttt{w3Steps}
and \texttt{w3Shift} is \texttt{w3Steps\_true\_nth},
\texttt{w3Steps\_false\_nth}, \texttt{w3Shift\_true\_nth} and
\texttt{w3Shift\_false\_nth}.)
This follows by substituting the displayed columns into
\eqref{setup:T} and \eqref{setup:spec}; in particular $T(P_x)=x$.
\subsection{Chains}\label{setup:subchains}

Walk the $d$ starting points in the order $0,r,2r,\ldots$ modulo $d$.
By Lemma~\ref{setup:orbit} this is a single cycle, and each step
advances the start by $r$. The starts in one residue class modulo $r$
are traversed consecutively. Starting at $j<r$, we visit the terms of
$j,j+r,j+2r,\ldots$ below $N=d-r$ (possibly none), then the first term
at least $N$, which starts a B segment. This groups the $d$ segments into $r$
\emph{chains}, chain $j$ for the residue $j\in[0,r)$.

\begin{lemma}[Chains]\label{setup:bound}
Let $0<r<d$ and $0\le j<r$, and put
$L_j=\lfloor (d-r)/r\rfloor+[j<t]$ where $t=(d-r)\bmod r$. For all
$i\ge0$,
\[
 j+ri<d-r \iff i<L_j,\qquad j+ri<d \iff i\le L_j .
\]
\end{lemma}
Comparing $j+ri$ with $qr+t$ and $(q+1)r+t$ proves both assertions.
Chain $j$ has $L_j$ S segments and $L_j+1$ segments in all; if $L_j=0$
it starts directly with B. (Lean: \texttt{w3\_bound}; $L_j$ is \texttt{w3Len}.)

\begin{lemma}[Partition into chains]\label{setup:partition}
Let $0<r<d$. Every $x<d$ is uniquely of the form $x=j+ri$ with
$j<r$ and $i\le L_j$.
\end{lemma}

\noindent(Lean: \texttt{w3\_partition}.) Take quotient and remainder modulo $r$ and apply the preceding bounds. Thus chain $j$ consists of
$L_j$ S segments, starting at $j,j+r,\ldots,j+(L_j-1)r$, and of one B
segment, starting at $j+L_jr$, which lies in $[N,N+r)$; the B segment
of a chain returns the walk to the first start of the next chain in the
orbit order. Since
$\sum_{j<r}L_j=(q+1)t+q(r-t)=d-r$, the chains carry altogether $d-r$
S segments and $r$ B segments, as they must by
Lemma~\ref{setup:sources}.
\section{Local states and letters}\label{local:sec}

Call the levels rows. A mask $m$ for a step $(h,h',c)$ is an integer
$0\le m<2^{2h}$. Bit $2i+s$ records the edge from row $i$ in direction
$s$. It may be set only if $0\le i+c-s<h'$ (Lean: \texttt{w3OK}).
For a $2$-factor, write $z_i$ for the number of selected incoming edges
at row $i$ and $o_i$ for the number of set bits in positions $2i,2i+1$.
\begin{equation}\label{local:degree}
 z_i+o_i=2,\qquad z'_j=\#\{(i,s):\text{bit }2i+s\text{ set},\ i+c=j+s\}.
\end{equation}
Here $z'$ is the next column's incoming vector. A \emph{run} iterates
these equations along a list of steps (Lean: \texttt{w3Row}, \texttt{w3Run}).
Given $z$, enumerate all masks by choosing $2-z_i$ available bits in each
row independently, discarding impossible choices. Applying the same rule
recursively to $z'$ lists all runs, by induction on the remaining length
(Lean: \texttt{w3\_rows}, \texttt{w3\_enum}).
\subsection{Return states}\label{local:return}

Let $Z_x$ be the incoming vector at $x$ and $Q_x$ its sum.
The preceding and following steps have types $(3,4,1)$ and $(4,3,0)$.
At rows $0,3$ there is just one possible edge on each side, so both
must be used. Thus $Z_x=(1,i,j,1)$ with $0\le i,j\le2$.
Summing \eqref{local:degree} at a column of height $h$ sends a total
$Q$ to $2h-Q$. Iterating along either list of Section~\ref{setup:subseg}
gives $Q_x+Q_{R(x)}=6$, so $2\le Q_x\le4$.

\begin{lemma}[Return table]\label{local:ret}
If $Q_x=2$, then $x<N$, $Z_{R(x)}=(1,1,1,1)$ and the second mask is zero.
If $Q_x=3$, both endpoint vectors are $(1,0,1,1)$ or $(1,1,0,1)$,
and deleting just the last mask gives a run ending at $(1,1,1)$ on
$P_{R(x)}$.
\end{lemma}
\begin{proof}
For each of the nine initial vectors and each step list, enumerate runs
as above, retaining only the nine allowed endpoint shapes. Checking the
stated implications on this finite list is the Lean table
\texttt{w3\_return\_tab} (\texttt{w3\_return}). For the zero mask,
$Q_x=2$ implies $Z_x=(1,0,0,1)$, so the first mask selects six edges.
They arrive at the three rows of the next column, which has height
three; each row can receive at most two edges, so every row receives
exactly two, its degree is already two, and the second mask is zero
(Lean: \texttt{w3G\_gap}, a finite check over the runs from
$(1,0,0,1)$).
\end{proof}
\subsection{Letters}\label{local:letters}

Consider shifted runs between cuts with incoming vectors $(1,1,1)$.
The letters are the ten \emph{S letters} $0,\ldots,9$, for $x<N$, and
the \emph{B letter}, for $x\ge N$, so eleven letters, encoded as
\texttt{Fin 11} with $B=10$ (Lean: \texttt{w3Letter}, \texttt{w3Word}).
The masks of the letters are the lists \texttt{w3Masks}:
\begin{center}
\begin{tabular}{c|l||c|l}
$l$&masks&$l$&masks\\ \hline
0&\texttt{26, 185, 8, 62, 133}&5&\texttt{22, 173, 32, 55, 133}\\
1&\texttt{26, 185, 4, 59, 161}&6&\texttt{22, 173, 16, 31, 161}\\
2&\texttt{26, 185, 4, 55, 133}&7&\texttt{22, 157, 8, 62, 133}\\
3&\texttt{26, 181, 1, 62, 133}&8&\texttt{22, 157, 4, 59, 161}\\
4&\texttt{22, 173, 32, 59, 161}&9&\texttt{22, 157, 4, 55, 133}\\[2pt]
\multicolumn{4}{c}{$B$:\ \texttt{22, 173, 16, 47, 1, 62, 133}}
\end{tabular}
\end{center}
A mask is written in decimal; bit $2i$ is the $+a$ edge from row $i$,
bit $2i+1$ the $-b$ edge. Thus the first mask $26=11010_2$ of the
letter $0$ selects bits $1,3,4$, hence directions $1,1,0$ in rows $0,1,2$.
\begin{lemma}[Letter enumeration]\label{local:letterslem}
Let $\beta$ be a Boolean, true standing for $x\ge N$. A list $m$ of masks runs from
$(1,1,1)$ to $(1,1,1)$ along the shifted segment for $\beta$ if and only if
there is a letter $l$ with \texttt{w3Masks} $l=m$ and
$[l=B]=\beta$; this $l$ is then unique. In particular \texttt{w3Masks} is
injective. (Lean: \texttt{w3\_letters}, \texttt{w3\_masks\_inj}.)
\end{lemma}
\begin{proof}
Enumerate the two shifted step lists by \eqref{local:degree}, keeping
only runs with the prescribed final vector. The table lists the results
of this finite check; its entries are distinct. (Lean: \texttt{w3\_letters},
\texttt{w3\_masks\_inj}.)
\end{proof}
\subsection{Ports}\label{local:ports}

A letter is flanked by two cut columns, the cut at $x$ on its left and
the cut at $(x+r)\bmod d$ on its right; the cut columns have height $3$.
A flat colouring of a letter reads, as in \texttt{w3Flat}, a value
$f(k,i)$ for $k=0,\ldots,L$, where the $k$-th column is the $k$-th
column of the type list \texttt{w3Shift} and the columns $0$ and $L$
are the two cut columns. The \emph{ports} of the letter are the rows
$0,1,2$ of these two cut columns. Inside the letter
the ports are joined by paths, and the type of a port pairing says
which two of the ports at one end are joined:
\[
 12\ \colon\ \text{rows 1 and 2 joined},\qquad
 01\ \colon\ \text{rows 0 and 1 joined};
\]
the remaining row is the \emph{free} row of that side (Lean:
\texttt{w3Free}). The types are the Boolean functions \texttt{w3Left}
and \texttt{w3Right}, with true meaning $12$:
\[
 \texttt{w3Left}\ l=1\iff l\in\{3,7,8,9\},\qquad
 \texttt{w3Right}\ l=0\iff l\in\{2,5,6,9\};
\]
in particular $B$ has left type $01$ and right type $12$ (Lean:
\texttt{w3Left}, \texttt{w3Right}, \texttt{w3\_B}). The condition
connecting a colouring $\lambda$ of the left end and $\rho$ of the right end,
namely that $\lambda$ is constant on the pair of the left type and $\rho$ on
the pair of the right type and the colours of the two free rows agree, is
\texttt{w3Ports} (Lean: \texttt{w3Pair}, \texttt{w3Ports}).

\begin{lemma}[Ports]\label{local:portslem}
Let $l$ be a letter and $f$ a flat colouring of its shifted segment
(a two-colouring equal across each selected edge). Then $f$ restricted to the
first column belongs to \texttt{w3Ports} with $f$ restricted to the
last column. Moreover, if $f$ is constant on the three rows at each
end, then $f$ is constant on the rows of every column of the letter.
(Lean: \texttt{w3\_ports}.)
\end{lemma}
\begin{proof}
For each letter a finite list of paths is given in Lean
(\texttt{w3Routes}, used by \texttt{w3Links}): paths of steps inside
the letter joining the left ports $1$ and $2$ (or $0$ and $1$), the
right ports likewise, and the two free ports; each path is a list of
cells, consecutive cells joined by a selected edge of the letter, and
the \texttt{decide} statement \texttt{w3Links} verifies all of them.
A flat colouring is constant along a path, since each step is a
selected edge and the colours at its ends agree (\texttt{w3Walk\_eq},
\texttt{w3Link\_eq}); with a constant colour at both ends the
propagation covers every row of the letter. Both statements are the
two clauses of \texttt{w3\_ports}.
\end{proof}

\begin{lemma}[Extension of a port pairing]\label{local:extend}
Let $l$ be a letter and let $\lambda,\rho$ be colourings of the rows at its
left and right ends satisfying \texttt{w3Ports}. Then there is a flat colouring of the
shifted segment of $l$ restricting to $\lambda$ and $\rho$. (Lean:
\texttt{w3\_extend}.)
\end{lemma}
\begin{proof}
Assign the three paths the colours of the left pair, the free ports
and the right pair respectively. To check the assignment directly,
start at each port and follow the unique unused continuation at each
internal vertex, marking the visited cells. For the eleven mask lists
these paths cover every cell, as checked by the local path certificates.
The prescribed endpoint colours agree on each path by hypothesis.
\end{proof}
\section{Tours and words}\label{glue:sec}

This section turns the local analysis into a bijection between the tours of
the projection graph, counted as edge sets, and the legal words of the letter
model. We keep the notation of the introduction and of the preceding sections:
$0<a<b$ coprime, $d=b-a>2$, $r=a\bmod d$, $a=2d+r$, $b=3d+r$, $H=5d+2r$,
$n=6b-d=3H+2d$, and $N=d-r$.

\subsection{The cycle criterion}\label{glue:criterion}
\begin{lemma}[Cycle criterion]\label{glue:cycleiff}
Let $G$ have vertex set $[0,n)$ with $n\ge3$, and let $E$ be a finite set of
unordered pairs of vertices. Then $E$ is the edge set of a tour of $G$ if and
only if
\begin{enumerate}
\item[(i)] every edge of $E$ joins two adjacent vertices of $G$, and every
  vertex of $G$ lies on exactly two edges of $E$;
\item[(ii)] every two-colouring of the vertices that is constant on the edges of
  $E$ is constant on all vertices.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose first that $E$ is the edge set of a Hamiltonian cycle $C$ through all
vertices. Then $E\subseteq G$ and every vertex is visited once by the cycle,
hence lies on its two incident edges, so (i) holds. For (ii), let $f$ be a two-colouring constant on
the edges of $C$, and list the vertices of $C$ in cyclic order
$v_0,v_1,\ldots,v_{n-1}$; they are all distinct and $f(v_i)=f(v_{i+1})$ for all
$i$ (indices modulo $n$), so $f$ is constant on the cycle. This is the easy
direction of \texttt{w3\_cycle\_iff}; in the formalization the colourings take
values in \texttt{Bool}.

Conversely, assume (i) and (ii). Let $H_E$ be the graph with vertex set $[0,n)$
and edge set $E$. By (i) the degree of every vertex of $H_E$ is two, so every
connected component of $H_E$ is a cycle; since $G$ has at least three vertices
and contains no vertex joined to itself, each such cycle has length at least
three. If there were two components, no edge of $E$ would join a vertex of the
first component $P$ to a vertex outside $P$, so the indicator function of $P$
would be constant on the edges of $E$; by (ii) this function would be constant,
so the complement of $P$ would be empty and $H_E$ a single cycle through all
vertices. Reading this cycle from any vertex yields a Hamiltonian
cycle of $G$ with edge set $E$. In the formalization the component is the
connected component of the vertex $0$, the function tested is the indicator of
its vertex set, and the cycle is provided by the graph library's theorem that a
connected graph whose vertices all have degree two contains a spanning cycle;
this is the other direction of \texttt{w3\_cycle\_iff}.
\end{proof}

Applied to the projection graph, the cycle criterion takes the following form.
Recall that the graph $\Pi(a,b,n)$ has vertex set $[0,n)$ and that edges join
vertices at distance $a$ or $b$.

\begin{lemma}\label{glue:cycle}
Let $0<r<d$ and $2<d$, and let $E$ be a set of edges of
$\Pi(2d+r,3d+r,6(3d+r)-d)$. Then $E$ is the edge set of a tour if and only if
every vertex lies on exactly two edges of $E$ and every two-colouring constant
on the edges of $E$ is constant.
\end{lemma}

This is the preceding criterion since $n>2$ (Lean: \texttt{w3\_cycle\_iff}).
\subsection{Edge sets read as masks}\label{glue:masks}

For graph edges $E$, the predicate \texttt{w3Use} indicates membership
of the unique oriented edge at $(u,i,s)$ in $E$.
A \emph{reading} of $E$ assigns to each segment start $x<d$ a list of masks,
one for each step of the segment, such that every used edge of the segment is
recorded in the bit of its mask: for each $x<d$ the list has the length of the
segment's step list, every entry is admissible for the corresponding step
specification, and for every column, level and direction of the segment the
edge is used if and only if the corresponding bit of the mask is set. This is
the predicate \texttt{w3Reads}, with the parameter \texttt{t} selecting the
unshifted step lists \texttt{w3Steps} or the shifted lists \texttt{w3Shift}.
Both readings below are available, one on the unshifted and one on the shifted
segments.

A reading always exists: prescribing, for each column, the set of bits at
positions below $2h$ is asking for a number with prescribed low bits, which
exists by a straightforward induction on the number of bits
(\texttt{w3Pack}).

\begin{lemma}\label{glue:exists}
Let $0<r<d$, let $E$ be an arbitrary set of unordered pairs of vertices and let
$t$ be either family of segment lists. Then $E$ has a reading.
\end{lemma}

\noindent(Lean: \texttt{w3\_read\_exists}.) The chosen reading is canonical:

\begin{lemma}\label{glue:uniq}
Let $0<r<d$, let $E$ be a set of unordered pairs of vertices, let $t$ be a
family of segment lists and let $M$ and $M'$ be two readings of $E$ for $t$. Then $M_x=M'_x$ for every $x<d$.
\end{lemma}

\begin{proof}
Both lists have the same length, and two bit vectors of equal length with the
same set bits are equal: for every bit position $2i+s$, the reading condition
says that bit $2i+s$ of $M_x$ is set exactly when the edge at that position is
used, and the same holds for $M'_x$, so all bits agree. This is
\texttt{w3\_read\_unique}.
\end{proof}

A word $W$ assigns a letter to every $x<d$, and every letter carries a fixed
mask list \texttt{w3Masks} of five or seven entries (five for the letters
$0,\ldots,9$, seven for the letter $B$), exactly as long as the step list of a
segment of the corresponding type (Lean: \texttt{w3\_size}). If $E$ realizes
the word $W$, meaning
that $E$ consists exactly of the edges the masks of $W$ select (the predicate
\texttt{w3Rep} of the formalization), then the masks of $W$ form a reading:

\begin{lemma}\label{glue:repreads}
Let $0<r<d$ and let $E$ realize a word $W$ of the correct shape, meaning that its
letter at $x$ is $B$ exactly when $d\le x+r$, that is, when $x\ge N$. Then the lists
$M_x=\texttt{w3Masks}(W_x)$, with $W_x$ the letter of $W$ at $x$ for $x<d$, form
a reading of $E$ on the shifted segments.
\end{lemma}

\noindent(Lean: \texttt{w3\_rep\_reads}.) By the shape condition the letter at $x$
is an S letter on an S segment and the letter $B$ on a B segment, so each
mask list has the length of the shifted step list.

Indeed each list is admissible by the letter enumeration, and shifted
sources are unique, so no other list can change any of its bits.

Write $Z_x$ as above for the incoming vector of a $2$-factor at $x$.
Its unshifted reading runs from $Z_x$ to $Z_{R(x)}$ by the degree
equations (Lean: \texttt{w3\_runs}).
\begin{lemma}[Shifted runs]\label{glue:shift}
Let $0<r<d$, let $E$ be a set of edges of the projection graph, and let $M$ be a reading of $E$ on the shifted segments. Then $E$
is a $2$-factor in which every cut column carries exactly one outgoing edge at each of
its three levels if and only if for every $x<d$ the masks $M_x$ run from the
state $(1,1,1)$ back to the state $(1,1,1)$ along the shifted step list of $x$.
\end{lemma}

In one direction the degree equations hold and each cut has one
incoming and one outgoing edge per level. Conversely the terminal
vectors agree with the initial ones at every junction, giving the
degree equations throughout, since shifted sources partition the columns.
\noindent(Lean: \texttt{w3\_shift\_runs}.) The cut column of $x$ is the shifted
source column $x+3d+r=x+b$, and the condition that it carries one outgoing edge at each
of its three levels is the predicate \texttt{w3I} of the formalization. The
state $(1,1,1)$ is the state in which every level of the column has one used
edge leaving to the right and one entering from the left.

A word is \emph{legal} when its $B$-letters are precisely the positions $x\ge N$
and every two consecutive positions along the return map carry compatible right
and left ports; the latter means that the right port type of the letter at $x$
differs from the left port type of the letter at $R(x)$ (Lean: \texttt{w3Legal},
built from \texttt{w3Shape} and the compatibility predicate \texttt{w3Compat}).

\subsection{Patched colourings}\label{glue:patched}

A colouring of the vertices is constant on the edges of $E$ when $f(v)=f(w)$
for every unordered pair $\{v,w\}$ in the set $E$.

A colouring of the vertices that is constant on the edges of $E$ can be written
down in a different coordinate system. Read every vertex in its column and
level, $v=u+Hi$ with $u<H$ and $i<w(u)$, and choose a reading $M$ for
either family of segment lists (shifted or unshifted).
A \emph{patched colouring} assigns a colour $F_x(k,i)$ to each column index
$k\in\{0,\ldots,L(x)\}$ of the segment of $x$, including the terminal
column $k=L(x)$, and each level $i$ below the height of that column, subject
to two conditions. First, each edge used by the mask of step $k$ receives the
same colour at its two endpoints: if the bit $2i+s$ of the mask of step $k$ is
set, then $F_x(k,i)=F_x(k+1,i+c-s)$, where $c$ is the carry of the step (the
local condition \texttt{w3Flat}). Second, the terminal column, included
in each patch, must match the next initial column at every level:
$F_x(L,i)=F_{R(x)}(0,i)$ for all levels there. This is
\texttt{w3Patch}. A patched colouring is \emph{solid} if a single colour is
assigned to all positions: for some $c$, every entry $F_x(k,i)$ with $x<d$, $k$
a step index and $i$ below the source height of step $k$ equals $c$ (Lean:
\texttt{w3Solid}).

A patched colouring extends to one colouring of the whole vertex set: every
vertex is $f_k+Hi$ for exactly one triple $(x,k,i)$ with $x<d$, $k<L(x)$ and
$i<w(f_k)$, where $f$ is the column list of the segment of $x$ (of the same
family as $M$; Lemma~\ref{setup:sources} and its shifted analogue, Lean:
\texttt{w3\_sources}), and the local and matching conditions make the
assignment well defined where segments meet. This is the construction of
\texttt{w3ColorLift} used inside \texttt{w3\_color}.

\begin{lemma}[Patched colourings]\label{glue:color}
Let $0<r<d$, let $E$ be a set of edges of the projection graph, let $t$ be a
family of segment lists and let $M$ be a reading of $E$ for $t$. Then the
following are equivalent: every two-colouring constant on the edges of $E$ is
constant on all vertices; and every patched
colouring of $E$ with respect to $M$ is solid.
\end{lemma}

\noindent(Lean: \texttt{w3\_color}.) The assumption that $E$ consists of graph
edges is used to locate every used edge at a known (column, level, direction),
so that the bits of the masks and the edges of the graph describe the same
edges. In the Lean statement the two sides are the predicate \texttt{w3Mono}
and the assertion that every patched colouring is solid.

\subsection{No ghost in a tour}\label{glue:ghost}

Let $E$ be a tour of the projection graph, so by the cycle criterion $E$ is a
$2$-factor and every colouring constant on $E$ is constant. Let $M$ be its
reading on the unshifted segments, and let $Z_x$ be the incoming vector
at $x$ as in Section~\ref{local:return}.

\begin{lemma}[Ghost lemma]\label{glue:noghost}
Let $0<r<d$, $2<d$, $\gcd(r,d)=1$ and let $E$ be a tour of the projection
graph. Then every cut column carries exactly one outgoing edge at each of its three
levels; in symbols, for every $x<d$ and $0\le i<3$ the number of used edges
leaving level $i$ of the column $x+b$ is one.
\end{lemma}

\noindent(Lean: \texttt{w3\_noGhost}.) A $2$-factor failing the conclusion is
a \emph{ghost}. The proof is by contradiction and follows the formal proof;
we reproduce it because the argument is not immediate from the return table.

\begin{proof}
Assume that some cut column carries two or zero edges at some level.

By Section~\ref{local:return} the total of the state $Z_x$ is at least two at
every $x$, and the totals of $Z_x$ and $Z_{R(x)}$ add up to six; moreover, by
Lemma~\ref{local:ret}, a total of $3$ at $x$ forces each endpoint state to be
$(1,0,1,1)$ or $(1,1,0,1)$ and gives the incoming state $(1,1,1)$, hence one
outgoing edge at each level, at the cut $P_{R(x)}$. Since the totals at $x$
and $R(x)$ add up to six and $R$ is a single cycle
(Lemma~\ref{setup:orbit}), either every total is $3$, and then every cut
satisfies the conclusion because $R$ is onto, or no total is $3$ and the
totals alternate between $2$ and $4$ around the orbit. By assumption
the second case holds.
Choose $x_0<d$ with total $2$ at $Z_{x_0}$, put $x_1=R(x_0)$ and $x_2=R^2(x_0)$.
The three residues $x_0$, $x_1$, $x_2$ are pairwise distinct: $x_1\ne x_0$
since $(x+r)\bmod d\ne x$ for $0<r<d$ (Lean: \texttt{w3G\_R\_ne}), and
$x_2\ne x_0$ since $((x+r)\bmod d+r)\bmod d\ne x$, because $2r\ne d$: if
$d=2r$ then $r$ would divide $d$ and $r\ne1$ ($r=1$ gives $d=2$, contrary to
$2<d$), contradicting $\gcd(r,d)=1$ (Lean: \texttt{w3G\_R2\_ne}). At a total of $2$, the state is
$(1,0,0,1)$: the two ends must each contribute one and no further entry is
possible (Lean: \texttt{w3G\_ends\_sum2}). In that case Lemma~\ref{local:ret} also
says that both $x_0$ and $x_2$ start short segments whose second
masks (step $k=1$) vanish (Lean: \texttt{w3G\_gap}).
Now define a colouring of the positions of the patched system: position
$(x,k,i)$ is assigned the colour $1$ if $x=x_0$ and $k\ge2$, or $x=x_1$, or
$x=x_2$ and $k<2$, and $0$ otherwise.

This is a patched colouring. For $x\notin\{x_0,x_1,x_2\}$ all entries vanish.
Within a segment the colour changes only across those two empty
masks, so every selected edge has equally coloured endpoints.
Since every segment has length $L\ge5>2$, at every level the terminal
colour ($k=L$) is one precisely for $x_0,x_1$, and the initial colour
($k=0$) is one precisely for $x_1,x_2$. Since $x_1=R(x_0)$, $x_2=R(x_1)$
and $R$ is bijective, this verifies $F_x(L,i)=F_{R(x)}(0,i)$ for all
$x<d$ and all levels $i$.
The patched colouring is not solid: position $(x_0,0,0)$ has colour $0$ and
position $(x_0,2,0)$ has colour $1$, since $x_0\ne x_1$ and $x_0\ne x_2$. The
patched colouring lemma turns it into a colouring of the vertices, constant on
the edges of $E$ but not constant, contradicting the cycle criterion for a
tour.
\end{proof}

\subsection{Decoding and encoding}\label{glue:codec}

Decoding. Let $E$ be a $2$-factor with no ghost. Choose a reading $M$ on the
shifted segments. By the shifted-run criterion the masks $M_x$ run from
$(1,1,1)$ to $(1,1,1)$ for every $x<d$. Let $\beta_x$ be the Boolean
$[x\ge N]$ of Lemma~\ref{local:letterslem}. By that lemma the run $M_x$
along the shifted step list for $\beta_x$ is realized by exactly one
letter, namely the unique letter $l$ with $[l=B]=\beta_x$ and with mask
list $M_x$ (Lean: \texttt{w3\_letters}; uniqueness rests on
\texttt{w3\_masks\_inj}, which says that distinct letters have distinct
mask lists). Since $\beta_x=1$ exactly when $x\ge N$, which is the shape
condition, this selects at each $x$ a unique letter and the word has the
correct shape.

\begin{lemma}[Decoding]\label{glue:decode}
Let $2<d$, $0<r<d$, $\gcd(r,d)=1$ and let $E$ be a set of graph edges that is a
$2$-factor with no ghost, that is, every vertex lies on exactly two edges of $E$
and every cut column carries exactly one outgoing edge at each of its three levels. Then
there is exactly one word $W$ such that $W$ has the correct shape and $E$
realizes $W$.
\end{lemma}

\begin{proof}
Existence is the construction above; uniqueness is the uniqueness of readings
(Lemma~\ref{glue:uniq}) together with the injectivity of letters in the mask lists.
This is \texttt{w3\_decode}.
\end{proof}

Encoding. Conversely, choose a word $W$ with the correct shape. Every letter is
admissible at its position (Lean: \texttt{w3\_mask\_mem}); hence the masks of
$W$ define at each $x$ a run of the shifted step list from $(1,1,1)$ to
$(1,1,1)$ (Lean: \texttt{w3\_shape\_run}); selecting all edges that some mask
selects gives a set $E$ of graph edges that realizes $W$. By the shifted-run
criterion $E$ is a $2$-factor with no ghost.

\begin{lemma}[Encoding]\label{glue:encode}
Let $2<d$, $0<r<d$, $\gcd(r,d)=1$ and let $W$ be a word with the correct shape.
There is exactly one set $E$ of edges of the projection graph such that $E$
realizes $W$, every vertex lies on exactly two edges of $E$, and every cut
column carries exactly one outgoing edge at each level.
\end{lemma}

\begin{proof}
Existence follows from the construction above. Each graph edge has a unique
orientation, so its corresponding mask bit determines membership in any
realizing set by definition. Thus every such set consists precisely of the
edges selected by $W$ (Lean: \texttt{w3\_orient}, \texttt{w3Rep}, \texttt{w3\_encode}).
\end{proof}

\subsection{Connectivity and legality}\label{glue:join}
\begin{lemma}[Connectivity]\label{glue:joincr}
Let $2<d$, $0<r<d$, $\gcd(r,d)=1$, let $W$ be a word of the prescribed shape and let $E$ realize $W$.
Then $E$ is connected (every colouring constant on $E$ is constant) if and only
if $W$ is legal.
\end{lemma}

\begin{proof}
Assume first that $W$ is legal. Let $F$ be a patched colouring, and write
$A_x(i)$ for the colour of row $i$ on the cut $P_x$, at the start of
the shifted segment of $x$. By Lemma~\ref{local:portslem}, the
letter at $x$ pairs two of the levels of that column according to the
left type of that letter. The predecessor $y$ with $R(y)=x$ imposes its right type on the same column. Legality says that these two types differ at every
$x$, so two different pairings are imposed on the three colours
$A_x(0),A_x(1),A_x(2)$; the pairing $01$ says that levels $0$ and $1$ agree,
the pairing $12$ says that levels $1$ and $2$ agree, and two different pairings
therefore force all three levels to agree (Lean: \texttt{w3JoinPair}). Moreover
the third clause of the port conditions at $x$ states that the colour at the
remaining level of the left side equals that at the remaining level of the right
side; by the preceding constancy both remaining levels carry the common colour,
so the common colours at $P_x$ and $P_{R(x)}$ coincide.
Since $R$ is a single cycle (here
$\gcd(r,d)=1$ is used), induction along $0,R(0),R^2(0),\ldots$ shows that this
common colour is the same at all ports.
The second assertion of Lemma~\ref{local:portslem} now forces every
internal cell to have that colour, so the colouring is solid.
(Lean: \texttt{w3\_join}.)

Conversely, if two facing pairings coincide at some cut $P_{x_0}$, colour
their common pair on $P_{x_0}$ one and every other port on all cuts zero. All free ports are zero, so
Lemma~\ref{local:extend} extends the prescription independently on
each letter. The extensions match, but the exceptional cut has both
colours. By Lemma~\ref{glue:color} the graph is disconnected.
\end{proof}

\subsection{Tours and legal words}\label{glue:bij}

Combining the pieces gives the promised bijection.

\begin{theorem}[Tours are legal words]\label{glue:main}
Let $2<d$, $0<r<d$ and $\gcd(r,d)=1$. Then the set of tours of
$\Pi(2d+r,3d+r,6(3d+r)-d)$ is in bijection with the set of legal words of
length $d$.
\end{theorem}

\begin{proof}
Every tour is a $2$-factor with no ghost by the cycle criterion (its two
conditions are united in \texttt{w3\_cycle}) and the ghost lemma, and it is
connected, so its decoded word is legal. Conversely, a legal word has the
required shape, so by the encoding lemma it encodes to a $2$-factor with no
ghost, which by the connectivity lemma is connected, hence a tour by the
cycle criterion. Decoding followed by encoding returns the given set by the
uniqueness part of the encoding lemma, and encoding followed by decoding returns
the given word by the uniqueness part of the decoding lemma. Hence the maps are
mutually inverse bijections.
\end{proof}

\noindent(Lean: \texttt{w3\_bij}, with \texttt{w3\_decode}, \texttt{w3\_encode},
\texttt{w3\_noGhost} and \texttt{w3\_join} as its ingredients.)
\section{The case $\alpha=4$}\label{a4:sec}

Throughout this section $0<a<b$ are coprime, $d=b-a>2$, $r=a\bmod d$ and
$\lfloor b/d\rfloor=4$. Division with remainder gives
$a=3d+r$, $b=4d+r$, $n=2\alpha b-d=8b-d$, and $0<r<d$ with $\gcd(r,d)=1$.
We repeat the proof of Sections~\ref{setup:cols}--\ref{glue:sec} and list
exactly what changes; any statement not mentioned here is unchanged, with
\texttt{w4}-names in place of the \texttt{w3}-names. The count itself is
completed at the end of the section. The formalization is the sixteen
modules \path{Proofs/Conj4W_*.lean}; the main theorem is
\texttt{tour\_count\_a4}.

\subsection{Columns, the first-return walk and segments}\label{a4:cols}

Put $H=a+b=7d+2r$. Then
\[
 n=8(4d+r)-d=31d+8r=4H+3d .
\]
Write every vertex uniquely as $v=u+Hi$, $0\le u<H$ (Lean:
\texttt{w4Coord}, \texttt{w4\_coord}). The height of column $u$ is now
\[
 w(u)=5\ \text{if }u<3d,\qquad w(u)=4\ \text{if }3d\le u<H
\]
(Lean: \texttt{w4\_height}). The step is $T(u)=(u+a)\bmod H=u+a$ if
$u<b$ and $u-b$ otherwise, with carry $c(u)=[b\le u]=[4d+r\le u]$
(Lean: \texttt{w4\_next}, \texttt{w4\_carry}). The orientation of edges
and the level equation $i+c(u)=j+s$ along an $s$-edge are as in
Section~\ref{setup:substep} (Lean: \texttt{w4\_orient},
\texttt{w4\_layer}, specification \texttt{w4SpecAt}). Since
$\gcd(a,H)=\gcd(3d+r,7d+2r)=\gcd(3d+r,d)=1$, $T$ is a single cycle on
the $H$ columns.

The walk $u\mapsto T(u)$ started at $0\le x<d$ has, by \texttt{w4Col\_vals},
\begin{equation}\label{a4:walk}
\begin{aligned}
(u_0,u_1,u_2,u_3)&=(x,x+3d+r,x+6d+2r,x+2d+r),\\
(u_4,u_5,u_6)&=(x+5d+2r,x+d+r,x+4d+2r),\\
(u_7,u_8)&=(x+r,x+3d+2r)\quad(x+r\ge d).
\end{aligned}
\end{equation}

\begin{lemma}[First return]\label{a4:return}
Let $0\le x<d$ and let $L=7$ if $x+r<d$ and $L=9$ otherwise. Then
$d\le u_k$ for $0<k<L$ and $u_L=(x+r)\bmod d<d$.
\end{lemma}
\noindent(Lean: \texttt{w4\_first}.) As before $R(x)=(x+r)\bmod d$ is a
single cycle on $[0,d)$ (Lean: \texttt{w4\_orbit}).

The \emph{segment of $x$} is the list of source columns
$u_0(x),\ldots,u_{L-1}(x)$, an S segment if $x<N:=d-r$ (seven source
columns) and a B segment if $x\ge N$ (nine). Over all $x$ the segments
partition the columns: $7(d-r)+9r=7d+2r=H$.

\begin{lemma}[Source columns]\label{a4:sources}
Let $0<r<d$ and $0\le u<H$. In either family, counted separately, the
column $u$ occurs exactly once: in the unshifted family as $u_k(x)$ for a
unique pair $(x,k)$ with $x<d$ and $k<L(x)$, and in the shifted family as
the corresponding entry of the shifted column list for a unique such pair.
\end{lemma}
\noindent(Lean: \texttt{w4\_sources}, with the count
\texttt{w4\_sources\_count}.) The step lists, read off
\eqref{a4:walk} through heights $5$ ($u<3d$) and $4$, carry as above,
are, for an S segment,
\[
(5,4,0),\ (4,4,0),\ (4,5,1),\ (5,4,0),\ (4,5,1),\ (5,4,0),\ (4,5,1),
\]
and for a B segment,
\[
(5,4,0),\ (4,4,0),\ (4,4,1),\ (4,4,0),\ (4,5,1),\ (5,4,0),\ (4,5,1),\
(5,4,0),\ (4,5,1),
\]
the lists \texttt{w4Steps false} and \texttt{w4Steps true}
(Lean: \texttt{w4Steps\_false\_nth}, \texttt{w4Steps\_true\_nth}).

The cut is shifted by two steps from the $\alpha=3$ case. Put
$P_x=x+d$; then $T(P_x)=x+b$ and $T(x+b)=x$, with specifications
$(5,4,0)$ and $(4,5,1)$. The \emph{shifted segment of $x$} is
$P_x,\,x+b,\,u_0(x),\ldots,u_{L-3}(x)$: its first two columns, $P_x$ and
$x+b$, are the last two source columns of the segment of the predecessor
of $x$; the last two source columns of the segment of $x$ itself are
dropped, since they are the first two columns of the shifted segment of
$R(x)$.
Its step list is $(5,4,0),(4,5,1)$ followed by the unshifted list with
the last two entries dropped, that is \texttt{w4Shift false} and
\texttt{w4Shift true} (Lean: \texttt{w4Shift\_false\_nth},
\texttt{w4Shift\_true\_nth}; column values \texttt{w4Cut\_vals}).

\begin{lemma}[Template]\label{a4:template}
Let $0<r<d$, $0\le x<d$ and let $f$ be the column list of the segment
of $x$, shifted or not. Then every column of $f$ lies in $[0,H)$, the
specification of the $k$-th entry is $\operatorname{spec}(f_k)$,
$f_{k+1}=T(f_k)$, and the column $f_L$ one step past the list is the
first column of the shifted segment of $R(x)$ if $f$ is shifted, and of
the unshifted segment of $R(x)$ otherwise.
\end{lemma}
\noindent(Lean: \texttt{w4\_template}, with \texttt{w4\_spec\_lookup}.)

The grouping into chains is unchanged. With
$L_j=\lfloor(d-r)/r\rfloor+[j<t]$, $t=(d-r)\bmod r$, chain $j$ has $L_j$
S segments followed by one B segment.

\begin{lemma}[Chains]\label{a4:bound}
Let $0<r<d$ and $0\le j<r$. For all $i\ge0$,
$j+ri<d-r\iff i<L_j$ and $j+ri<d\iff i\le L_j$, and every $x<d$ is
uniquely $x=j+ri$ with $j<r$ and $i\le L_j$.
\end{lemma}
\noindent(Lean: \texttt{w4\_bound}, \texttt{w4\_partition}; $L_j$ is
\texttt{w4Len}.)

\subsection{Return states and letters}\label{a4:local}

The local degree equations \eqref{local:degree} and the enumeration of
runs are unchanged (Lean: \texttt{w4OK}, \texttt{w4Row}, \texttt{w4Run},
\texttt{w4Enum}, \texttt{w4\_rows}, \texttt{w4\_enum}), now with column
heights $5$ and $4$.

Let $Z_x$ be the incoming vector at $x$ and $Q_x$ its sum. The steps
into and out of $x$ are $(4,5,1)$ and $(5,4,0)$. At rows $0$ and $4$
there is just one possible edge on each side, the other direction
leaving the row range of the neighbouring column, so both must be used;
a middle row can receive at most two edges. Thus
$Z_x=(1,i,j,k,1)$ with $0\le i,j,k\le2$ (Lean: \texttt{w4Ends}); it now
has five entries. Summing \eqref{local:degree} along either step list gives
$Q_x+Q_{R(x)}=6$, so $2\le Q_x\le4$.

\begin{lemma}[Return table]\label{a4:ret}
For a run between two such end states, $Q_x+Q_{R(x)}=6$. If $Q_x=2$
then the segment is an S segment, $Z_x=(1,0,0,0,1)$, and the second
mask is zero. If $Q_x=3$, the prefix obtained from the unshifted run by
deleting its last two masks is a run from $Z_x$ to $(1,1,1,1,1)$.
\end{lemma}
\begin{proof}
Enumerate the runs from the $27$ initial vectors over the two step
lists and retain the allowed end shapes; the stated implications are
checked on this finite list (Lean: \texttt{w4\_return}, table
\texttt{w4\_return\_tab}). For the vanishing mask: $Q_x=2$ gives
$Z_x=(1,0,0,0,1)$ (Lean: \texttt{w4G\_ends\_sum2}), so the first mask
selects eight edges, arriving at the four rows of a column of height
four, each receiving at most two; hence every row receives exactly
two, its degree is already two, and the second mask is zero (Lean:
\texttt{w4G\_gap}).
\end{proof}

Consider shifted runs between cuts with incoming vectors
$\texttt{one}=(1,1,1,1,1)$. The letters are the thirty-five
\emph{S letters} $0,\ldots,34$, for $x<N$, and the \emph{B letter}
$35$, for $x\ge N$, encoded as \texttt{Fin 36} (Lean: \texttt{w4Letter},
\texttt{w4Word}). Their masks \texttt{w4Masks} are:
\begin{center}
\footnotesize
\begin{tabular}{c|l||c|l}
$l$&masks&$l$&masks\\ \hline
0&\texttt{677, 98, 749, 32, 251, 545, 122}&18&\texttt{677, 82, 637, 16, 223, 545, 122}\\
1&\texttt{677, 98, 749, 32, 251, 529, 94}&19&\texttt{677, 82, 637, 16, 223, 529, 94}\\
2&\texttt{677, 98, 749, 32, 247, 517, 122}&20&\texttt{661, 74, 761, 8, 254, 517, 122}\\
3&\texttt{677, 98, 749, 16, 239, 641, 94}&21&\texttt{661, 74, 761, 4, 251, 545, 122}\\
4&\texttt{677, 98, 749, 16, 223, 545, 122}&22&\texttt{661, 74, 761, 4, 251, 529, 94}\\
5&\texttt{677, 98, 749, 16, 223, 529, 94}&23&\texttt{661, 74, 761, 4, 247, 517, 122}\\
6&\texttt{677, 98, 733, 8, 254, 517, 122}&24&\texttt{661, 74, 757, 1, 254, 517, 122}\\
7&\texttt{677, 98, 733, 4, 251, 545, 122}&25&\texttt{661, 70, 749, 32, 251, 545, 122}\\
8&\texttt{677, 98, 733, 4, 251, 529, 94}&26&\texttt{661, 70, 749, 32, 251, 529, 94}\\
9&\texttt{677, 98, 733, 4, 247, 517, 122}&27&\texttt{661, 70, 749, 32, 247, 517, 122}\\
10&\texttt{677, 82, 701, 128, 239, 641, 94}&28&\texttt{661, 70, 749, 16, 239, 641, 94}\\
11&\texttt{677, 82, 701, 128, 223, 545, 122}&29&\texttt{661, 70, 749, 16, 223, 545, 122}\\
12&\texttt{677, 82, 701, 128, 223, 529, 94}&30&\texttt{661, 70, 749, 16, 223, 529, 94}\\
13&\texttt{677, 82, 701, 64, 127, 641, 94}&31&\texttt{661, 70, 733, 8, 254, 517, 122}\\
14&\texttt{677, 82, 637, 32, 251, 545, 122}&32&\texttt{661, 70, 733, 4, 251, 545, 122}\\
15&\texttt{677, 82, 637, 32, 251, 529, 94}&33&\texttt{661, 70, 733, 4, 251, 529, 94}\\
16&\texttt{677, 82, 637, 32, 247, 517, 122}&34&\texttt{661, 70, 733, 4, 247, 517, 122}\\
17&\texttt{677, 82, 637, 16, 239, 641, 94}& &\\[2pt]
\multicolumn{4}{c}{$B$:\ \texttt{677, 82, 701, 64, 191, 1, 254, 517, 122}}
\end{tabular}
\end{center}
A mask is written in decimal; bit $2i$ is the $+a$ edge from row $i$ and
bit $2i+1$ the $-b$ edge, exactly as in Section~\ref{local:letters}.

\begin{lemma}[Letter enumeration]\label{a4:letterslem}
Let $\beta$ be a Boolean, true standing for $x\ge N$. A list $m$ of
masks runs from $(1,1,1,1,1)$ to $(1,1,1,1,1)$ along the shifted
segment for $\beta$ if and only if there is a letter $l$ with
\texttt{w4Masks} $l=m$ and $[l=B]=\beta$; this $l$ is then unique. In
particular \texttt{w4Masks} is injective.
\end{lemma}
\noindent(Lean: \texttt{w4\_letters}, \texttt{w4\_masks\_inj}; the finite
check is \texttt{w4\_shift\_enum}, admissibility of each letter is
\texttt{w4\_mask\_mem}.)

\subsection{Ports}\label{a4:ports}

A letter is flanked by the cut columns $P_x=x+d$ and $P_{R(x)}$, now of
height five. The \emph{ports} are the rows $0,\ldots,4$ of these two
columns. A port pairing at one end joins two pairs of rows; the
remaining row of that end is \emph{free}. There are four types, named by their
pairings:
\[
 A\colon 03,\,12\ (\text{free }4),\qquad
 B'\colon 12,\,34\ (\text{free }0),\qquad
 C\colon 01,\,23\ (\text{free }4),\qquad
 D'\colon 14,\,23\ (\text{free }0).
\]
In Lean the types are the values of \texttt{Fin 4} with $C=0$, $A=1$,
$B'=2$, $D'=3$, given by \texttt{w4Left} and \texttt{w4Right}; the pairing
condition is \texttt{w4Pair} via the representative table \texttt{w4Rep},
the free row is \texttt{w4Free}, and for colourings $\lambda$ of the
left end and $\rho$ of the right end, \texttt{w4Ports} $l\,\lambda\rho$
says that $\lambda$ is constant on the left pairs of $l$, $\rho$ is
constant on the right pairs, and the colours of the two free rows
agree. The left type is $A$ for
$l\in\{0,1,2,3,4,5,10,11,12,13\}$ (and also for $B$), $B'$ for
$l\in\{6,7,8,9,14,15,16,17,18,19\}$, $C$ for
$l\in\{20,21,22,23,25,26,27,28,29,30\}$ and $D'$ for
$l\in\{24,31,32,33,34\}$; the right type is $A$ for
$l\in\{5,12,13,19,30\}$, $B'$ for
$l\in\{1,3,8,10,15,17,22,26,28,33\}$, $C$ for
$l\in\{2,4,9,11,16,18,23,27,29,34\}$ and $D'$ for
$l\in\{0,6,7,14,20,21,24,25,31,32\}$ (and also for $B$). In particular $B$ has
left type $A$ and right type $D'$ (Lean: \texttt{w4\_B}).

Two letters $l,m$ in consecutive positions are \emph{compatible} when
the right type of $l$ and the left type of $m$ at their common cut are
$A$ and $D'$ in some order, or $B'$ and $C$ in some order; in Lean this
is \texttt{w4Compat} $l\,m$, namely
\texttt{w4Right} $l+2=\texttt{w4Left}$ $m$ in \texttt{Fin 4}. No other
facing pair of types is compatible.

\begin{lemma}[Ports]\label{a4:portslem}
Let $l$ be a letter and $f$ a flat colouring of its shifted segment.
Then $f$ restricted to the first column belongs to \texttt{w4Ports}
with $f$ restricted to the last column. Moreover, if $f$ is constant on
the five rows at each end, then $f$ is constant on the rows of every
column of the letter.
\end{lemma}
\noindent(Lean: \texttt{w4\_ports}, by the path certificates
\texttt{w4Links}; internal constancy is \texttt{w4Interior} in
\path{Conj4W_Color}, via its path tables \texttt{w4Tail},
\texttt{w4End}.)

\begin{lemma}[Extension of a port pairing]\label{a4:extend}
Let $l$ be a letter and let $\lambda,\rho$ be colourings of the rows
at its left and right ends satisfying \texttt{w4Ports}. Then there is
a flat colouring of the shifted segment of $l$ restricting to
$\lambda$ and $\rho$.
\end{lemma}
\noindent(Lean: \texttt{w4\_extend}, by the labelling certificate
\texttt{w4Paint}; the five paths joining the two left pairs, the two
right pairs and the two free rows cover every cell, as the three paths
do in Lemma~\ref{local:extend}.)

\subsection{Tours and legal words}\label{a4:glue}

The cycle criterion is the same statement about an arbitrary graph
(Lemma~\ref{glue:cycleiff}); applied to $\Pi(3d+r,4d+r,8(4d+r)-d)$ it
says that an edge set $E$ is a tour if and only if it is a $2$-factor
and every colouring constant on $E$ is constant (Lean: \texttt{w4\_cycle},
a direct application of \texttt{w3\_cycle\_iff} inside
\path{Conj4W_Cycle}).

Readings, patched colourings and the shifted-run criterion are as in
Section~\ref{glue:masks} and Section~\ref{glue:patched}, with
\texttt{w4Reads}, \texttt{w4Patch}, \texttt{w4Solid} and the state
$\texttt{one}=(1,1,1,1,1)$ in place of their $\alpha=3$ counterparts.
Existence and uniqueness of readings are \texttt{w4\_read\_exists} and
\texttt{w4\_read\_unique}; the masks of a word of the correct shape
realize a reading on the shifted segments (\texttt{w4\_rep\_reads},
for the edge-set predicate \texttt{w4RepE} of \path{Conj4W_Graph};
the name \texttt{w4Rep} is reused for port representatives). The
unshifted reading of a $2$-factor runs from $Z_x$ to $Z_{R(x)}$, and a
total of $3$ at $x$ gives, through the $Q_x=3$ assertion of
Lemma~\ref{a4:ret}, exactly one outgoing edge at each of the five
levels of the cut $P_{R(x)}$ (Lean: \texttt{w4\_runs}).

\begin{lemma}[Shifted runs]\label{a4:shift}
Let $0<r<d$, let $E$ be a set of edges of the projection graph, and let
$M$ be a reading of $E$ on the shifted segments. Then $E$ is a
$2$-factor in which every cut column $P_x=x+d$ carries exactly one
outgoing edge at each of its five levels if and only if for every
$x<d$ the masks $M_x$ run from $\texttt{one}$ back to $\texttt{one}$
along the shifted step list of $x$.
\end{lemma}
\noindent(Lean: \texttt{w4\_shift\_runs}; the cut condition is the
predicate \texttt{w4I}.)

\begin{lemma}[Patched colourings]\label{a4:color}
Let $0<r<d$, let $E$ be a set of edges of the projection graph, let $t$
be a family of segment lists and let $M$ be a reading of $E$ for $t$.
Then every two-colouring constant on the edges of $E$ is constant if
and only if every patched colouring of $E$ with respect to $M$ is
solid.
\end{lemma}
\noindent(Lean: \texttt{w4\_color}.)

\paragraph{No ghost in a tour.}
\begin{lemma}[Ghost lemma]\label{a4:noghost}
Let $0<r<d$, $2<d$, $\gcd(r,d)=1$ and let $E$ be a tour of the
projection graph $\Pi(3d+r,4d+r,8(4d+r)-d)$. Then every cut column
$P_x=x+d$ carries exactly one outgoing edge at each of its five levels.
\end{lemma}
\noindent(Lean: \texttt{w4\_noGhost}.) The proof is the one in
Section~\ref{glue:ghost}; we list the differences. The end states have
five entries $(1,i,j,k,1)$ and totals in $\{2,3,4\}$ adding to $6$
along $R$. Since $R$ is a single cycle (\texttt{w4\_orbit}), either
every total is $3$, and the $Q_x=3$ assertion of Lemma~\ref{a4:ret}
gives the conclusion at every cut, or the totals alternate between
$2$ and $4$. In the second case pick $x_0$ of total
$2$ and put $x_1=R(x_0)$, $x_2=R^2(x_0)$; the three are pairwise
distinct since $R(x)\ne x$ and $R^2(x)\ne x$ (the latter because
$d=2r$ would contradict $\gcd(r,d)=1$ with $2<d$; Lean:
\texttt{w4Gh\_R\_ne}, \texttt{w4Gh\_R2\_ne}). At $x_0$ and $x_2$ the
state is $(1,0,0,0,1)$ and the second mask (step $k=1$) vanishes
(Lemma~\ref{a4:ret}). Colour position $(x,k,i)$ with colour $1$ if
$x=x_0$ and $k\ge2$, or $x=x_1$, or $x=x_2$ and $k<2$, and $0$
otherwise; the breakpoint is again $k=2$, and every segment has length
at least $7>2$, so the terminal colour is $1$ exactly for $x_0,x_1$ and
the initial colour is $1$ exactly for $x_1,x_2$; since $x_1=R(x_0)$ and
$x_2=R(x_1)$, the terminal colour at $x$ agrees with the initial colour
at $R(x)$ for every $x$.
This patched colouring is not solid, since $(x_0,0,0)$ has colour $0$
and $(x_0,2,0)$ has colour $1$, contradicting Lemma~\ref{a4:color}
and the cycle criterion.

Decoding and encoding are as in Section~\ref{glue:codec}: a $2$-factor
with no ghost decodes to a unique word of the correct shape, and a
word of the correct shape encodes to a unique $2$-factor with no ghost
(Lean: \texttt{w4\_decode}, \texttt{w4\_encode}).

\begin{lemma}[Connectivity]\label{a4:join}
Let $2<d$, $0<r<d$, $\gcd(r,d)=1$, let $W$ be a word of the prescribed
shape and let $E$ realize $W$. Then $E$ is connected if and only if
$W$ is legal, where legal means compatible at every $x$ in the sense
of \texttt{w4Compat}.
\end{lemma}
\noindent(Lean: \texttt{w4\_join}.) What changes lies in the proof.
Each letter imposes its left pairing on the five colours of the cut
$P_x$, and its predecessor imposes its right pairing on the same five
colours. Compatible facing types ($A$ with $D'$, or $B'$ with $C$)
have pairings whose union connects all five rows, so the five colours
at every cut agree; the free-row clause of \texttt{w4Ports} then
identifies the common colours at consecutive cuts, and induction along
the single $R$-cycle, with Lemma~\ref{a4:portslem}, makes every
patched colouring solid. Conversely, at an incompatible cut there is a
nonconstant colouring of the five rows satisfying both pairings and
taking the value $0$ at both free rows; prescribing it at that cut and
$0$ at all other ports extends letter by letter by
Lemma~\ref{a4:extend} to a patched colouring that is not solid.

\begin{theorem}[Tours are legal words]\label{a4:main}
Let $2<d$, $0<r<d$ and $\gcd(r,d)=1$. Then the set of tours of
$\Pi(3d+r,4d+r,8(4d+r)-d)$ is in bijection with the set of legal words
of length $d$.
\end{theorem}
\noindent(Lean: \texttt{w4\_bij}, from \texttt{w4\_cycle},
\texttt{w4\_noGhost}, \texttt{w4\_decode}, \texttt{w4\_encode} and
\texttt{w4\_join}, exactly as in Section~\ref{glue:bij}.)

\subsection{Chains and their weights for $\alpha=4$}\label{a4:chainsub}

Throughout this subsection $0<r<d$, with $d$, $r$ and the port types as
in the preceding subsections of this section. A legal word is a word
$W:[0,d)\to\{0,\ldots,34,B\}$: the letter $B$ occupies exactly the
positions $x\ge N=d-r$, and consecutive positions $x\to(x+r)\bmod d$
carry compatible ports, that is, the right type of $W_x$ may be
followed by the left type of $W_{(x+r)\bmod d}$ (Lean: \texttt{w4Shape},
\texttt{w4Legal}, \texttt{w4Compat}; \texttt{w4Compat} $l$ $m$ is the
identity $\texttt{w4Right}\,l+2=\texttt{w4Left}\,m$ in
$\texttt{Fin}\,4$). If also $d>2$ and $\gcd(r,d)=1$, then the tours of
$\Pi(3d+r,4d+r,8(4d+r)-d)$ are in bijection with the legal words
(Lean: \texttt{w4\_bij}), so it remains to count the legal words.
Write as before $N=d-r=qr+t$ with $0\le t<r$ and
$L_j=\lfloor (d-r)/r\rfloor+[j<t]$ for $0\le j<r$ (Lean:
\texttt{w4Len}).

\begin{definition}\label{a4:chaindef}
An \emph{$h$-chain} for $\alpha=4$ is a list
$f\in\{0,\ldots,34\}^h$ such that the word
$B\,f_0\,f_1\cdots f_{h-1}\,B$ is compatible at all $h+1$ junctions.
(Lean: \texttt{w4Chain} $h$ $f$, where $\texttt{w4Letter}=\texttt{Fin}\,36$,
the letters $0,\ldots,34$ are the S letters, and $B$ is the letter
$35$; the junctions are the conditions \texttt{w4Compat} at every
consecutive pair, including $h=0$, where the single junction $B\to B$
is checked.)
\end{definition}

The letter $B$ has left type $A$ and right type $D'$ (Lean:
\texttt{w4\_B}: \texttt{w4Left} $35=1$, \texttt{w4Right} $35=3$ in the
numbering $0,1,2,3$ of the four port types). Reading the left and
right types of the $35$ S letters from \texttt{w4Left} and
\texttt{w4Right} (\path{Conj4W_Model}), the letters fall into the classes
of Table~\ref{a4:classtab}. The letter $B$ is the extra row
$(A,D')$.

\begin{table}[htbp]
\centering
\caption{Numbers of S letters of each left/right type pair for
$\alpha=4$: the entry in row $X$, column $Y$ is the number of S
letters with left type $X$ and right type $Y$; the last row is the
letter $B$. In \texttt{Fin}\,4 the types are $A=1$, $B'=2$, $C=0$,
$D'=3$.}
\label{a4:classtab}
\begin{tabular}{c|cccc}
left \textbackslash\ right & $A$ & $B'$ & $C$ & $D'$\\ \hline
$A$   & $3$ & $3$ & $3$ & $1$\\
$B'$  & $1$ & $3$ & $3$ & $3$\\
$C$   & $1$ & $3$ & $3$ & $3$\\
$D'$  & $0$ & $1$ & $1$ & $3$\\[2pt]
$B$   & \multicolumn{4}{c}{one letter, of type $(A,D')$}
\end{tabular}
\end{table}

Two features of this table drive the count. First, the required left
type after a right type $B'$ is $C$ and after $C$ is $B'$, but the $B'$
and $C$ rows of the table coincide, so the two right types can be
merged into a single state for the count below. Second,
compatibility is very rigid: a
right type $A$ may be followed only by a left type $D'$, a right type
$B'$ only by a left type $C$, a right type $C$ only by a left type
$B'$, and a right type $D'$ only by a left type $A$ (in
\texttt{Fin}\,4 arithmetic, with the numbering above, the required
left type is the right type plus $2$). In the merged order
$(CB', A, D')$ the S letters therefore act by the $3\times3$ transfer
matrix
\[
 U=\begin{pmatrix}6&1&3\\2&0&3\\6&3&1\end{pmatrix},
\]
where $U_{XY}$ is the number of S letters with right type in class
$Y$ that may follow a letter with right type in class $X$. Indeed,
grouping the column order $(A,B',C,D')$ of Table~\ref{a4:classtab}
into the merged order $(CB',A,D')$:
\begin{itemize}
\item after a right type in $CB'$, the next letter has left type $B'$
  or $C$ (according as the preceding right type was $C$ or $B'$); both
  rows are $(1,3,3,3)$, which regroups to $(3+3,1,3)=(6,1,3)$;
\item after a right type $A$, the next letter has left type $D'$; the
  $D'$ row $(0,1,1,3)$ regroups to $(1+1,0,3)=(2,0,3)$;
\item after a right type $D'$, the next letter has left type $A$; the
  $A$ row $(3,3,3,1)$ regroups to $(3+3,3,1)=(6,3,1)$.
\end{itemize}
In Lean the multiplicities are the matrix
\texttt{w4N} on \texttt{Fin}\,4, proved from the actual
\texttt{Fin}\,35 letter table by \texttt{w4N\_count}:
\texttt{w4N} $b$ $t$ is the number of S letters $l$ with \texttt{w4Left}
$l=b$ and \texttt{w4NextL} $l=t$, where \texttt{w4NextL} $l$ is
\texttt{w4Right} $l+2$, the left type required after $l$.

An $h$-chain starts after a $B$, whose right type is $D'$, so it
starts in state $D'$; and it ends before a $B$, whose left type is
$A$, so the last junction requires the final running state to be the
one that requires left type $A$, namely right type $D'$ again. Hence
an $h$-chain is a word of $h$ S letters whose running state starts
and ends at $D'$, and the number of $h$-chains is the entry
$(D',D')$ of $U^h$, that is, the $(3,3)$ entry in the merged order
above:
\[
 \#\{h\text{-chains}\}=(U^h)_{D'D'}.
\]
For $h=0$ this entry is $1$ (the empty chain, its single junction
$B\to B$ being compatible since $B$ has right type $D'$ and left
type $A$); for $h=1$ it is $U_{D'D'}=1$, the unique $1$-chain being
the single S letter of left type $A$ and right type $D'$; and for
$h=2$ it is $(U^2)_{D'D'}=6\cdot3+3\cdot3+1\cdot1=28$ (the third row
of $U$ dotted with the third column of $U$), as the matrix $U^2$
displayed below confirms.

The matrix $U$ satisfies the cubic identity
\[
 U^3=7U^2+23U-20I_3,\qquad\text{that is,}\qquad
 U^3+20I_3=7U^2+23U,
\]
as is checked by multiplying $3\times3$ matrices:
$U^2=\begin{pmatrix}56&15&24\\30&11&9\\48&9&28\end{pmatrix}$ and
$U^3=\begin{pmatrix}510&128&237\\256&57&132\\474&132&199\end{pmatrix}
=7U^2+23U-20I_3$. Multiplying the identity by $U^h$ and taking the
$(D',D')$ entry gives, for every $h\ge0$,
\[
 (U^{h+3})_{D'D'}+20\,(U^h)_{D'D'}
   =7\,(U^{h+2})_{D'D'}+23\,(U^{h+1})_{D'D'},
\]
so the $(D',D')$ entries of the powers of $U$ obey the recurrence of
\eqref{setup:g4} with initial values $1,1,28$; they are therefore
the numbers $g_4(h)$ of \eqref{setup:g4}:
$1,1,28,199,2017,18136,\ldots$

\begin{lemma}[Chain weights for $\alpha=4$]\label{a4:weight}
Let $h\ge0$. The number of $h$-chains for $\alpha=4$ is $g_4(h)$.
\end{lemma}
\noindent(Lean: \texttt{w4\_chain\_card}.)
\begin{proof}
As in Definition~\ref{a4:chaindef}, a letter $B$ may stand at both
ends of the list; its right type is $D'$, and compatibility at its
junction with $f_0$ is the start of the running state at $D'$. Each S
letter advances the required left type according to $U$, and the last
junction with $B$ requires the final state $D'$. So the number of
$h$-chains is $(U^h)_{D'D'}$, and the matrix identity above gives the
recurrence with initial values $1,1,28$, hence the count is $g_4(h)$.
In Lean the same count is carried out as a recursion over the $35$
letters: \texttt{w4Chain} $h$ $f$ is rewritten as \texttt{w4Path} $h$
$1$ $f$ (the virtual predecessor $B$ satisfies
$(\texttt{w4Right}\,35)+2=1$),
the counts \texttt{w4Cnt} $h$ $b$ over the four required left types
$b$ agree with the vector recursion \texttt{w4V} driven by
\texttt{w4N} (\texttt{w4Cnt\_eq}; \texttt{w4N} is proved from the
\texttt{Fin}\,35 table by \texttt{w4N\_count}), which satisfies the
cubic relation \texttt{w4V\_rec}. On the other hand, the merged
$3$-state vector \texttt{w4State} satisfies \texttt{w4State\_rec}
(the coordinate form of the cubic identity, proved by induction from
its case $h=0$), and \texttt{w4\_step} identifies its third
coordinate with $g_4$; the two recurrences, with the same initial values, are matched in
\texttt{w4V\_eq\_g4}, and
\texttt{w4\_chain\_card} is the resulting card equality
$\texttt{Nat.card}\,\{f:\texttt{Fin}\,h\to\texttt{Fin}\,35\mathbin{//}
\texttt{w4Chain}\,h\,f\}=g_4\,h$.
\end{proof}

\begin{lemma}[Splitting for $\alpha=4$]\label{a4:split}
Let $0<r<d$. There is a bijection between the legal words
$W:[0,d)\to\{0,\ldots,34,B\}$ for $\alpha=4$ and the families
$(f_j)_{j<r}$ that assign to each $j<r$ an $L_j$-chain. The forward
map sends $W$ to the chain read at the positions
$j,j+r,\ldots,j+(L_j-1)r$, and the inverse map places the letter $B$
at every position $x\ge N$ and the $i$-th letter of $f_j$ at the
position $j+ri<N$.
\end{lemma}
\noindent(Lean: \texttt{w4\_split}, an equivalence of types.)
\begin{proof}
The proof is the $\alpha=3$ proof of Lemma~\ref{back:split} with
$35$ S letters and the letter $B=35$ in place of $10$ S letters and
$B=10$: the shape condition of legality says $W_x=B$ exactly for
$x\ge N$, the compatibility of the inverse image at a junction
$x\to(x+r)\bmod d$ is the compatibility of the corresponding list,
including the junctions $N+j\to j$ at the wrap, and the two maps are
inverse because the decomposition $x=j+ri$ is unique. In Lean the
forward map is assembled from \texttt{w4\_read\_chain}, the inverse
is proved legal by \texttt{w4\_glue\_legal}, and the round trip is
\texttt{w4\_glue\_read}; see also \texttt{w4\_bound} and
\texttt{w4\_partition} for the decomposition $x=j+ri$.
\end{proof}

\begin{lemma}[Product formula for $\alpha=4$]\label{a4:product}
Let $0<r<d$. The number of legal words of length $d$ for
$\alpha=4$ is
\[
 \prod_{j=0}^{r-1} g_4(L_j)=g_4(q+1)^t\,g_4(q)^{r-t}.
\]
\end{lemma}
\noindent(Lean: \texttt{w4\_count}.)
\begin{proof}
By Lemma~\ref{a4:split} the legal words are a product of the finite
sets of $L_j$-chains, and by Lemma~\ref{a4:weight} the $j$-th factor
has $g_4(L_j)$ elements; for finite types the cardinality of a
product is the product of the cardinalities. Finally $L_j=q+1$ for
$j<t$ and $L_j=q$ for $t\le j<r$, so the product has $t$ factors
$g_4(q+1)$ and $r-t$ factors $g_4(q)$. In an empty class ($q=0$ and
$j\ge t$) the factor is $g_4(0)=1$, as it must be for the empty chain,
whose associated word $BB$ has its single junction $B\to B$ compatible.
In Lean this is \texttt{w4\_count}:
$\texttt{Nat.card}\,\{W:\texttt{w4Word}\,d\mathbin{//}
\texttt{w4Legal}\,r\,W\}
=g_4((d-r)/r+1)^{(d-r)\%r}\,g_4((d-r)/r)^{r-(d-r)\%r}$, proved through
\texttt{w4\_split} and \texttt{Nat.card\_pi}.
\end{proof}

\begin{corollary}\label{a4:large}
Under the hypotheses of Theorem~\ref{setup:main4}, if $2r>d$, then
$q=0$, $t=d-r$ and the number of tours is $g_4(1)^{d-r}=1$.
\end{corollary}
(Lean: \texttt{w4\_bij} and \texttt{w4\_count} give the count;
\texttt{w4\_large\_r} simplifies it.)
\begin{proof}
If $2r>d$, then $0\le d-r<r$, so the division $d-r=qr+t$ has
$q=0$ and $t=d-r$, and $g_4(1)=1$, $g_4(0)=1$. Hence every factor in
Lemma~\ref{a4:product} is $1$ and there is exactly one tour. In the
Lean statement the division and remainder are
\texttt{Nat.div\_eq\_of\_lt} and \texttt{Nat.mod\_eq\_of\_lt}, and the
value $g_4(1)=1$ is the second clause of the definition of
\texttt{g4} (\path{Conj4W_Defs}). This is Beluhov's Conjecture~3 for
$\alpha=4$: for even $\alpha$ and $2r>d$ the tour is unique, and
here it is counted, not merely shown to exist.
\end{proof}

\subsection{Proof of the main theorem for $\alpha=4$}\label{a4:mainproof}

\begin{proof}[Proof of Theorem~\ref{setup:main4}]
Let $d=b-a$ and $r=a\bmod d$. Since $\lfloor b/d\rfloor=4$ and
$d>2$, division with remainder gives $b=4d+r$ and $a=3d+r$; hence
$0<r<d$, $\gcd(r,d)=1$, and for $\alpha=4$ the order is
$n=2\alpha b-d=8b-d$ (Lean: \texttt{w4\_param\_eq}, which also gives
$2\lfloor b/d\rfloor b-d=8b-d$). By the bijection proved in the
preceding subsections of this section (the tours of $\Pi(a,b,n)$ are
in bijection with the legal words of length $d$ for $\alpha=4$;
Lean: \texttt{w4\_bij}, applied with $d>2$, $0<r<d$ and
$\gcd(r,d)=1$), and by Lemma~\ref{a4:product} there are
$g_4(q+1)^t\,g_4(q)^{r-t}$ of them (Lean: \texttt{w4\_count}). This
is the formula of Theorem~\ref{setup:main4}; the case $2r>d$ is
Corollary~\ref{a4:large}. Lean: \texttt{tour\_count\_a4} performs
exactly these three steps, rewriting the order through
\texttt{w4\_param\_eq}, passing to the legal words with
\texttt{w4\_bij} and evaluating with \texttt{w4\_count}.
\end{proof}

\section{The case $\alpha=5$}\label{a5:sec}

Throughout this section $0<a<b$ are coprime, $d=b-a>2$, $r=a\bmod d$ and
$\lfloor b/d\rfloor=5$. Division with remainder gives
$a=4d+r$, $b=5d+r$, $n=2\alpha b-d=10b-d$, and $0<r<d$ with
$\gcd(r,d)=1$. We repeat the proof of Sections~\ref{setup:cols}--\ref{glue:sec}
and of Section~\ref{a4:sec} and list exactly what changes; any statement
not mentioned here is unchanged, with \texttt{w5}-names in place of the
\texttt{w4}-names. The two genuine changes relative to $\alpha=4$ are the
height pattern of the columns, now $6$ and $5$ instead of $5$ and $4$, and
the position of the cut, moved three columns forward instead of two: the
cut column of $x$ is $P_x=x+6d+r$, of height five, and the shifted segment
of $x$ begins with the last three source columns of the segment of its
predecessor. Everything below is formalized in the twenty-two modules
\path{Proofs/Conj5W_*.lean}; the main theorem is \texttt{tour\_count\_a5}.

\subsection{Columns, the first-return walk and segments}\label{a5:cols}

Put $H=a+b=9d+2r$. Then
\[
 n=10(5d+r)-d=49d+10r=5H+4d .
\]
Write every vertex uniquely as $v=u+Hi$, $0\le u<H$ (Lean:
\texttt{w5Coord}, \texttt{w5\_coord}, in \path{Conj5W_Cols}). The height
of column $u$ is now
\[
 w(u)=6\ \text{if }u<4d,\qquad w(u)=5\ \text{if }4d\le u<H
\]
(Lean: \texttt{w5\_height}). The step is $T(u)=(u+a)\bmod H=u+a$ if
$u<b$ and $u-b$ otherwise, with carry $c(u)=[b\le u]=[5d+r\le u]$
(Lean: \texttt{w5\_next}, \texttt{w5\_carry}). The orientation of edges
and the level equation $i+c(u)=j+s$ along an $s$-edge are as in
Section~\ref{setup:substep} (Lean: \texttt{w5\_orient},
\texttt{w5\_layer}, specification \texttt{w5SpecAt}). Since
$\gcd(a,H)=\gcd(4d+r,9d+2r)=\gcd(4d+r,d)=1$, $T$ is a single cycle on
the $H$ columns.

The walk $u\mapsto T(u)$ started at $0\le x<d$ has, by
\texttt{w5\_col\_vals},
\begin{equation}\label{a5:walk}
\begin{aligned}
(u_0,u_1,u_2,u_3)&=(x,x+4d+r,x+8d+2r,x+3d+r),\\
(u_4,u_5,u_6)&=(x+7d+2r,x+2d+r,x+6d+2r),\\
(u_7,u_8)&=(x+d+r,x+5d+2r),\\
(u_9,u_{10})&=(x+r,x+4d+2r)\quad(x+r\ge d).
\end{aligned}
\end{equation}

\begin{lemma}[First return]\label{a5:return}
Let $0\le x<d$ and let $L=9$ if $x+r<d$ and $L=11$ otherwise. Then
$d\le u_k$ for $0<k<L$ and $u_L=(x+r)\bmod d<d$.
\end{lemma}
\noindent(Lean: \texttt{w5\_first}, with \texttt{w5\_col11} for
$u_{11}=x+r-d$ when $x+r\ge d$.) As before $R(x)=(x+r)\bmod d$ is a
single cycle on $[0,d)$ (Lean: \texttt{w5\_orbit}).

The \emph{segment of $x$} is the list of source columns
$u_0(x),\ldots,u_{L-1}(x)$, an S segment if $x<N:=d-r$ (nine source
columns) and a B segment if $x\ge N$ (eleven). Over all $x$ the segments
partition the columns: $9(d-r)+11r=9d+2r=H$.

\begin{lemma}[Source columns]\label{a5:sources}
Let $0<r<d$ and $0\le u<H$. In either family, counted separately, the
column $u$ occurs exactly once: in the unshifted family as $u_k(x)$ for a
unique pair $(x,k)$ with $x<d$ and $k<L(x)$, and in the shifted family as
the corresponding entry of the shifted column list for a unique such pair.
\end{lemma}
\noindent(Lean: \texttt{w5\_sources}, with the count
\texttt{w5\_sources\_count}.) The step lists, read off \eqref{a5:walk}
through heights $6$ ($u<4d$) and $5$, carry as above, are, for an S
segment ($L=9$),
\[
(6,5,0),\ (5,5,0),\ (5,6,1),\ (6,5,0),\ (5,6,1),\ (6,5,0),\ (5,6,1),\
(6,5,0),\ (5,6,1),
\]
and for a B segment ($L=11$),
\[
(6,5,0),\ (5,5,0),\ (5,5,1),\ (5,5,0),\ (5,6,1),\ (6,5,0),\ (5,6,1),\
(6,5,0),\ (5,6,1),\ (6,5,0),\ (5,6,1),
\]
the lists \texttt{w5Steps false} and \texttt{w5Steps true}
(\path{Conj5W_Model.lean}). The two lists agree in their first two steps;
the B list then inserts $(5,5,1),(5,5,0)$ and continues with the
remaining seven S steps, from the third S step $(5,6,1)$ on, unchanged.
In particular both lists end with the same three steps
$(5,6,1),(6,5,0),(5,6,1)$, analogous to the shared suffix
$(4,5,1),(5,4,0),(4,5,1)$ in $\alpha=4$.

The cut is moved three steps forward from the $\alpha=3$ case, and one
step further than in $\alpha=4$. Put $P_x=x+6d+r$, again of height five
since $4d\le P_x<H$; then $T(P_x)=x+d$ and $T(x+d)=x+5d+r$, and
$T(x+5d+r)=x$ (with specifications $(5,6,1)$, $(6,5,0)$, $(5,6,1)$), so
the \emph{shifted segment of $x$} is
$P_x,\,x+d,\,x+5d+r,\,u_0(x),\ldots,u_{L-4}(x)$: its first three
columns are the last three source columns of the segment of the
predecessor of $x$, and the last three source columns of the segment of
$x$ itself are dropped, since they are the first three columns of the
shifted segment of $R(x)$. Its step list is
$(5,6,1),(6,5,0),(5,6,1)$ followed by the unshifted list with the last
three entries dropped, that is \texttt{w5Shift false} and
\texttt{w5Shift true}, defined in \path{Conj5W_Model.lean} as exactly
that three-step prefix followed by
\texttt{(w5Steps big).dropLast.dropLast.dropLast}. The cut columns are
the function \texttt{w5Cut} (\path{Conj5W_Model.lean}), and the
assembled column lists are given in offset form by
\texttt{w5\_cols\_val}, and the shifted lists have the same length as the
unshifted ones (\texttt{w5\_specs\_len}, \texttt{w5\_size}).

\begin{lemma}[Template]\label{a5:template}
Let $0<r<d$, $0\le x<d$ and let $f$ be the column list of the segment
of $x$, shifted or not. Then every column of $f$ lies in $[0,H)$, the
specification of the $k$-th entry is $\operatorname{spec}(f_k)$,
$f_{k+1}=T(f_k)$, and the column $f_L$ one step past the list is the
first column of the shifted segment of $R(x)$ if $f$ is shifted, and of
the unshifted segment of $R(x)$ otherwise.
\end{lemma}
\noindent(Lean: \texttt{w5\_template}, with \texttt{w5\_spec\_lookup}.)
The grouping into chains is unchanged. With $L_j$ as in
Lemma~\ref{a4:bound} (here \texttt{w5Len}), chain $j$ has $L_j$ S
segments followed by one B segment.

\begin{lemma}[Chains]\label{a5:bound}
Let $0<r<d$ and $0\le j<r$. For all $i\ge0$,
$j+ri<d-r\iff i<L_j$ and $j+ri<d\iff i\le L_j$, and every $x<d$ is
uniquely $x=j+ri$ with $j<r$ and $i\le L_j$.
\end{lemma}
\noindent(Lean: \texttt{w5\_bound}, \texttt{w5\_partition};
$L_j$ is \texttt{w5Len}.)

\subsection{Return states and letters}\label{a5:local}

The local degree equations \eqref{local:degree} and the enumeration of
runs are unchanged (Lean: \texttt{w5OK}, \texttt{w5Row}, \texttt{w5Run},
\texttt{w5Enum}, \texttt{w5\_rows}, \texttt{w5\_enum}), now with column
heights $6$ and $5$. One point of implementation differs: the successor
state \texttt{w5Next} is computed with the list count \texttt{w5InF},
and the bridge to the \texttt{Finset} count \texttt{w5In} is the lemma
\texttt{w5InF\_eq}, proved by induction on the height.

Let $Z_x$ be the incoming vector at $x$ and $Q_x$ its sum. The steps
into and out of $x$ are $(5,6,1)$ and $(6,5,0)$. At rows $0$ and $5$
there is just one possible edge on each side, the other direction
leaving the row range of the neighbouring column, so both must be used;
a middle row can receive at most two edges. Thus
$Z_x=(1,i,j,k,\ell,1)$ with $0\le i,j,k,\ell\le2$ (Lean:
\texttt{w5Ends}); it now has six entries, so there are $3^4=81$ initial
vectors for each segment type. Summing \eqref{local:degree} along
either step list gives $Q_x+Q_{R(x)}=6$; since both end states have
sum at least $2$, this gives $2\le Q_x\le4$ in any run between end
states.

\begin{lemma}[Return table]\label{a5:ret}
For a run between two such end states, $Q_x+Q_{R(x)}=6$. If $Q_x=2$
then the segment is an S segment, $Z_x=(1,0,0,0,0,1)$, and the second
mask is zero. If $Q_x=3$, the prefix obtained from the unshifted run by
deleting its last three masks is a run from $Z_x$ to $(1,1,1,1,1)$.
\end{lemma}
\begin{proof}
Enumerate the runs from the $81$ initial vectors over the two step
lists and retain the allowed end shapes; the stated implications are
checked on this finite list. The vanishing mask is the argument of
Lemma~\ref{a4:ret} with one more row: $Q_x=2$ gives
$Z_x=(1,0,0,0,0,1)$ (Lean: \texttt{w5G\_ends\_sum2}), so the first mask
selects ten edges, arriving at the five rows of a column of height
five, each receiving at most two; hence every row receives exactly
two, its degree is already two, and the second mask is zero.

The finite check is organized differently from $\alpha=4$, because
enumerating whole runs from a single start state either splits into
too many paths or, with the end state left free, exceeds the
available memory (for instance when starting from $[1,0,0,0,1,1]$
with an unconstrained end state). Instead the check proceeds layer by layer, grouped by the total of the
start state. Writing a layer for the set of successor states
after one step, each layer is certified by one \texttt{decide +kernel}
lemma: from every state in the current layer, every admissible mask
(\texttt{w5RowsF}, the list version of \texttt{w5Row}) has its
successor \texttt{w5Next} in the next layer, proved by the predicate
\texttt{w5Check} (with an extra Boolean flag \texttt{zero} that
requires the mask to be $0$ when set) and advanced along a run by
\texttt{w5Advance}. The
layers are grouped by the sum $s$ of the start state, with
$2\le s\le10$; the modules \path{Conj5W_ReturnF} (S segments, $94$
\texttt{decide +kernel} pieces) and \path{Conj5W_ReturnT} (B segments,
$112$ pieces) carry the tables, and \path{Conj5W_Return} assembles them
into the lemma \texttt{w5\_return} below. No layer holds more than
$55$ states. Two features of the layers carry the extra conclusions.
For $s=2$ the second layer is the single zero state $[0,0,0,0,0]$ with
the flag forcing the second mask to be $0$; in the B case the third
layer is already empty, which excludes B segments, i.e.\ gives
$\beta=\mathrm{false}$.
For $s=3$ the run splits after the sixth step (S) respectively the eighth step
(B), exactly where the cut sits: the successor state
$[1,1,1,1,1]$ is separated from the remaining states (in the code the
filtered list \texttt{w5d0\_3\_5bad}, respectively \texttt{w5d1\_3\_7bad}),
and the non-all-one branch is shown to admit no end state at the final
layer, while the all-one branch is continued through the last three
steps to the end shapes with total $3$. This is the $Q_x=3$ assertion:
deleting the last three masks leaves a run from $Z_x$ to
$[1,1,1,1,1]$, the incoming vector of the cut column $P_{R(x)}$.
\end{proof}
\noindent(Lean: \texttt{w5\_return}, in \path{Conj5W_Return}; the three
conclusions are exactly the three clauses of \texttt{w5RetOK} in
\path{Conj5W_ReturnBase}. For $\alpha=4$ the corresponding statement
was \texttt{w4\_return} with table \texttt{w4\_return\_tab}; here there
is no single table; the layered certificates above replace it.)

Consider shifted runs between cuts with incoming vectors
$\texttt{w5One}=(1,1,1,1,1)$ (the abbreviation \texttt{w5One} in
\path{Conj5W_Masks}, the same all-one vector of length five as
\texttt{one} for $\alpha=4$; it is the incoming vector of a height-five
cut column, not an initial end state). The letters are the $126$
\emph{S letters}
$0,\ldots,125$, for $x<N$, and the \emph{B letter} $126$, for
$x\ge N$, encoded as \texttt{Fin 127} (Lean: \texttt{w5Letter},
\texttt{w5Word}, \texttt{w5Shape}). Their masks \texttt{w5Masks} are
listed in Appendix~\ref{app:a5masks}: every S letter has nine masks,
the B letter has eleven, and a mask is written in decimal with bit
$2i$ the $+a$ edge from row $i$ and bit $2i+1$ the $-b$ edge, exactly
as in Section~\ref{local:letters}. The lists are the definition
\texttt{w5Masks} in \path{Conj5W_Model.lean}, numbered in decreasing
lexicographic order of the mask list among S letters, with the B
letter last.

\begin{lemma}[Letter enumeration]\label{a5:letterslem}
Let $\beta$ be a Boolean, true standing for $x\ge N$. A list $m$ of
masks runs from $(1,1,1,1,1)$ to $(1,1,1,1,1)$ along the shifted
segment for $\beta$ if and only if there is a letter $l$ with
\texttt{w5Masks} $l=m$ and $[l=B]=\beta$; this $l$ is then unique. In
particular \texttt{w5Masks} is injective.
\end{lemma}
\noindent(Lean: \texttt{w5\_letters}, \texttt{w5\_masks\_inj}; the finite
check is \texttt{w5\_shift\_enum}, admissibility of each letter is
\texttt{w5\_mask\_mem}.)

\subsection{Ports}\label{a5:ports}

A letter is flanked by the cut columns $P_x=x+6d+r$ and $P_{R(x)}$, now
of height five. The \emph{ports} are the rows $0,\ldots,4$ of these two
columns. A port pairing at one end joins two pairs of rows; the
remaining row of that end is \emph{free}. There are the same four
types as for $\alpha=4$, and we keep the names $A$, $B'$, $C$, $D'$ for
them:
\[
 A\colon 03,\,12\ (\text{free }4),\qquad
 B'\colon 12,\,34\ (\text{free }0),\qquad
 C\colon 01,\,23\ (\text{free }4),\qquad
 D'\colon 14,\,23\ (\text{free }0).
\]
In Lean the types are again the values of \texttt{Fin 4} with $C=0$,
$A=1$, $B'=2$, $D'=3$, given by \texttt{w5Left} and \texttt{w5Right}
(the tables in \path{Conj5W_Model.lean}); the pairing condition is
\texttt{w5Pair} via the representative table \texttt{w5Rep}, the free
row is \texttt{w5Free}, and for colourings $\lambda$ of the left end
and $\rho$ of the right end, \texttt{w5Ports} $l\,\lambda\rho$ says
that $\lambda$ is constant on the left pairs of $l$, $\rho$ is
constant on the right pairs, and the colours of the two free rows
agree. The class table, read off \texttt{w5Left} and \texttt{w5Right},
is:

\begin{center}
\footnotesize
\begin{tabular}{c|l}
side & letters in each class \\ \hline
left $A$ ($1$) & $0$--$9$, $15$--$24$, $56$--$65$, $76$--$80$, and B\\
left $B'$ ($2$) & $10$--$14$, $25$--$34$, $66$--$75$, $81$--$90$\\
left $C$ ($0$) & $35$--$39$, $41$--$50$, $91$--$100$, $106$--$115$\\
left $D'$ ($3$) & $40$, $51$--$55$, $101$--$105$, $116$--$125$\\
right $A$ ($1$) & $9$, $20$, $23$, $24$, $34$, $50$, $61$, $64$, $65$, $75$,\\
 & $78$--$80$, $86$, $89$, $90$, $100$, $111$, $114$, $115$, $125$\\
right $B'$ ($2$) & $2$, $5$, $6$, $13$, $16$, $17$, $21$, $27$, $30$, $31$, $38$,\\
 & $43$, $46$, $47$, $54$, $57$, $58$, $62$, $68$, $71$, $72$, $76$, $82$,\\
 & $83$, $87$, $93$, $96$, $97$, $104$, $107$, $108$, $112$, $118$, $121$, $122$\\
right $C$ ($0$) & $3$, $7$, $8$, $14$, $18$, $19$, $22$, $28$, $32$, $33$, $39$,\\
 & $44$, $48$, $49$, $55$, $59$, $60$, $63$, $69$, $73$, $74$, $77$, $84$,\\
 & $85$, $88$, $94$, $98$, $99$, $105$, $109$, $110$, $113$, $119$, $123$, $124$\\
right $D'$ ($3$) & $0$, $1$, $4$, $10$--$12$, $15$, $25$, $26$, $29$, $35$--$37$,\\
 & $40$--$42$, $45$, $51$--$53$, $56$, $66$, $67$, $70$, $81$, $91$, $92$,\\
 & $95$, $101$--$103$, $106$, $116$, $117$, $120$, and B
\end{tabular}
\end{center}

In particular $B$ has left type $A$ and right type $D'$ (Lean:
\texttt{w5\_B}).

Two letters $l,m$ in consecutive positions are \emph{compatible} when
the right type of $l$ and the left type of $m$ at their common cut are
$A$ and $D'$ in some order, or $B'$ and $C$ in some order; in Lean this
is \texttt{w5Compat} $l\,m$, namely
\texttt{w5Right} $l+2=\texttt{w5Left}$ $m$ in \texttt{Fin 4}. No other
facing pair of types is compatible. The compatibility graph on the
four types is therefore the same pairing as for $\alpha=4$:
$0\leftrightarrow2$ and $1\leftrightarrow3$ (in the order
$C,A,B',D'$), i.e.\ $C$ is compatible with $B'$ and $A$ with $D'$.

\begin{lemma}[Ports]\label{a5:portslem}
Let $l$ be a letter and $f$ a flat colouring of its shifted segment.
Then $f$ restricted to the first column belongs to \texttt{w5Ports}
with $f$ restricted to the last column. Moreover, if $f$ is constant on
the five rows at each end, then $f$ is constant on the rows of every
column of the letter.
\end{lemma}
\noindent(Lean: \texttt{w5\_ports}, by the path certificates
\texttt{w5Links} in \path{Conj5W_Extend} (\texttt{w5Routes} in
\path{Conj5W_Routes}); internal constancy is \texttt{w5Interior},
via its path tables \texttt{w5Tail}, \texttt{w5End} in
\path{Conj5W_Color}.)

\begin{lemma}[Extension of a port pairing]\label{a5:extend}
Let $l$ be a letter and let $\lambda,\rho$ be colourings of the rows
at its left and right ends satisfying \texttt{w5Ports}. Then there is
a flat colouring of the shifted segment of $l$ restricting to
$\lambda$ and $\rho$.
\end{lemma}
\noindent(Lean: \texttt{w5\_extend}, by the labelling certificate
\texttt{w5Paint}; the five paths joining the two left pairs, the two
right pairs and the two free rows cover every cell, as the certificate
\texttt{w5Paint\_ok} verifies by one \texttt{decide +kernel} over all
letters.)

\subsection{Tours and legal words}\label{a5:glue}

The cycle criterion is the same statement about an arbitrary graph
(Lemma~\ref{glue:cycleiff}); applied to
$\Pi(4d+r,5d+r,10(5d+r)-d)$ it says that an edge set $E$ is a tour if
and only if it is a $2$-factor and every colouring constant on $E$ is
constant (Lean: \texttt{w5\_cycle}, a direct application of
\texttt{w3\_cycle\_iff} inside \path{Conj5W_Cycle}).

Readings, patched colourings and the shifted-run criterion are as in
Section~\ref{glue:masks} and Section~\ref{glue:patched}, with
\texttt{w5Reads}, \texttt{w5Patch}, \texttt{w5Solid} and the state
$\texttt{w5One}=(1,1,1,1,1)$ in place of their $\alpha=4$
counterparts. Existence and uniqueness of readings are
\texttt{w5\_read\_exists} and \texttt{w5\_read\_unique}; the masks of
a word of the correct shape realize a reading on the shifted segments
(\texttt{w5\_rep\_reads}, for the edge-set predicate \texttt{w5RepE}
of \path{Conj5W_Graph}; the name \texttt{w5Rep} is reused for port
representatives, as for $\alpha=4$). The unshifted reading of a
$2$-factor runs from $Z_x$ to $Z_{R(x)}$, and a total of $3$ at $x$
gives, through the $Q_x=3$ assertion of Lemma~\ref{a5:ret}, exactly one
outgoing edge at each of the five levels of the cut $P_{R(x)}$
(Lean: \texttt{w5\_runs}).

\begin{lemma}[Shifted runs]\label{a5:shift}
Let $0<r<d$, let $E$ be a set of edges of the projection graph, and let
$M$ be a reading of $E$ on the shifted segments. Then $E$ is a
$2$-factor in which every cut column $P_x=x+6d+r$ carries exactly one
outgoing edge at each of its five levels if and only if for every
$x<d$ the masks $M_x$ run from $\texttt{w5One}$ back to
$\texttt{w5One}$ along the shifted step list of $x$.
\end{lemma}
\noindent(Lean: \texttt{w5\_shift\_runs}; the cut condition is the
predicate \texttt{w5I}.)

\begin{lemma}[Patched colourings]\label{a5:color}
Let $0<r<d$, let $E$ be a set of edges of the projection graph, let $t$
be a family of segment lists (shifted or unshifted) and let $M$ be a
reading of $E$ for $t$.
Then every two-colouring constant on the edges of $E$ is constant if
and only if every patched colouring of $E$ with respect to $M$ is
solid.
\end{lemma}
\noindent(Lean: \texttt{w5\_color}.)

\paragraph{No ghost in a tour.}
\begin{lemma}[Ghost lemma]\label{a5:noghost}
Let $0<r<d$, $2<d$, $\gcd(r,d)=1$ and let $E$ be a tour of the
projection graph $\Pi(4d+r,5d+r,10(5d+r)-d)$. Then every cut column
$P_x=x+6d+r$ carries exactly one outgoing edge at each of its five
levels.
\end{lemma}
\noindent(Lean: \texttt{w5\_noGhost}.) The proof is the one in
Section~\ref{glue:ghost}; we list the differences. The end states have
six entries $(1,i,j,k,\ell,1)$ and totals in $\{2,3,4\}$ adding to $6$
along $R$. Since $R$ is a single cycle (\texttt{w5\_orbit}), either
every total is $3$, and the $Q_x=3$ assertion of Lemma~\ref{a5:ret}
gives the conclusion at every cut, or the totals alternate between
$2$ and $4$. In the second case pick $x_0$ of total $2$ and put
$x_1=R(x_0)$, $x_2=R^2(x_0)$; the three are pairwise distinct since
$R(x)\ne x$ and $R^2(x)\ne x$ (the latter because $d=2r$ would
contradict $\gcd(r,d)=1$ with $2<d$; Lean: \texttt{w5Gh\_R\_ne},
\texttt{w5Gh\_R2\_ne}, with \texttt{w5Gh\_R}, \texttt{w5Gh\_R\_inj}
and \texttt{w5Gh\_step} for the bookkeeping). At $x_0$ and $x_2$ the
state is $(1,0,0,0,0,1)$ and the second mask (step $k=1$) vanishes
(Lemma~\ref{a5:ret}). Colour position $(x,k,i)$ with colour $1$ if
$x=x_0$ and $k\ge2$, or $x=x_1$, or $x=x_2$ and $k<2$, and $0$
otherwise; the breakpoint is again $k=2$, and every segment has length
at least $9>2$, so the terminal colour is $1$ exactly for $x_0,x_1$
and the initial colour is $1$ exactly for $x_1,x_2$; since
$x_1=R(x_0)$ and $x_2=R(x_1)$, the terminal colour at $x$ agrees with
the initial colour at $R(x)$ for every $x$. The only length fact the
patching needs is $2\le L$ (\texttt{w5Gh\_len2}). This patched
colouring is not solid, since $(x_0,0,0)$ has colour $0$ and
$(x_0,2,0)$ has colour $1$, contradicting Lemma~\ref{a5:color} and
the cycle criterion.

Decoding and encoding are as in Section~\ref{glue:codec}: a $2$-factor
with no ghost decodes to a unique word of the correct shape, and a
word of the correct shape encodes to a unique $2$-factor with no ghost
(Lean: \texttt{w5\_decode}, with \texttt{w5\_decode\_word} and
\texttt{w5\_reads\_selected} for the two steps;
\texttt{w5\_encode}).

\begin{lemma}[Connectivity]\label{a5:join}
Let $2<d$, $0<r<d$, $\gcd(r,d)=1$, let $W$ be a word of the prescribed
shape and let $E$ realize $W$. Then $E$ is connected if and only if
$W$ is legal, where legal means compatible at every $x$ in the sense
of \texttt{w5Compat}.
\end{lemma}
\noindent(Lean: \texttt{w5\_join}.) Besides the letter table, the
proof proceeds as follows. Each letter imposes its left pairing on the
five colours of the cut $P_x$, and its predecessor imposes its right
pairing on the same five colours. Compatible facing types ($A$ with
$D'$, or $B'$ with $C$) have pairings whose union connects all five
rows, so the five colours at every cut agree; the free-row clause of
\texttt{w5Ports} then identifies the common colours at consecutive
cuts, and induction along the single $R$-cycle, with
Lemma~\ref{a5:portslem}, makes every patched colouring solid.
Conversely, at an incompatible cut there is a nonconstant colouring
of the five rows satisfying both pairings and taking the value $0$ at
both free rows; prescribing it at that cut and $0$ at all other ports
extends letter by letter by Lemma~\ref{a5:extend} to a patched
colouring that is not solid.

\begin{theorem}[Tours are legal words]\label{a5:main}
Let $2<d$, $0<r<d$ and $\gcd(r,d)=1$. Then the set of tours of
$\Pi(4d+r,5d+r,10(5d+r)-d)$ is in bijection with the set of legal words
of length $d$.
\end{theorem}
\noindent(Lean: \texttt{w5\_bij}, from \texttt{w5\_cycle},
\texttt{w5\_noGhost}, \texttt{w5\_decode}, \texttt{w5\_encode} and
\texttt{w5\_join}, exactly as in Section~\ref{glue:bij}.)

\subsection{Chains and their weights for $\alpha=5$}\label{a5:chainsub}

Throughout this subsection $0<r<d$, with $d$, $r$ and the port types as
in the preceding subsections of this section. A legal word is a word
$W:[0,d)\to\{0,\ldots,125,B\}$: the letter $B$ occupies exactly the
positions $x\ge N=d-r$, and consecutive positions $x\to(x+r)\bmod d$
carry compatible ports, that is, the right type of $W_x$ may be
followed by the left type of $W_{(x+r)\bmod d}$ (Lean: \texttt{w5Shape},
\texttt{w5Legal}, \texttt{w5Compat}; \texttt{w5Compat} $l$ $m$ is the
identity $\texttt{w5Right}\,l+2=\texttt{w5Left}\,m$ in
$\texttt{Fin}\,4$). If also $d>2$ and $\gcd(r,d)=1$, then the tours of
$\Pi(4d+r,5d+r,10(5d+r)-d)$ are in bijection with the legal words
(Lean: \texttt{w5\_bij}), so it remains to count the legal words.
Write as before $N=d-r=qr+t$ with $0\le t<r$ and
$L_j=\lfloor (d-r)/r\rfloor+[j<t]$ for $0\le j<r$ (Lean:
\texttt{w5Len}).

\begin{definition}\label{a5:chaindef}
An \emph{$h$-chain} for $\alpha=5$ is a list
$f\in\{0,\ldots,125\}^h$ such that the word
$B\,f_0\,f_1\cdots f_{h-1}\,B$ is compatible at all $h+1$ junctions.
(Lean: \texttt{w5Chain} $h$ $f$, where $\texttt{w5Letter}=\texttt{Fin}\,127$,
the letters $0,\ldots,125$ are the S letters, and $B$ is the letter
$126$; the junctions are the conditions \texttt{w5Compat} at every
consecutive pair, including $h=0$, where the single junction $B\to B$
is checked.)
\end{definition}

The letter $B$ has left type $A$ and right type $D'$ (Lean:
\texttt{w5\_B}: \texttt{w5Left} $126=1$, \texttt{w5Right} $126=3$ in the
numbering $0,1,2,3$ of the four port types). Reading the left and
right types of the $126$ S letters from \texttt{w5Left} and
\texttt{w5Right} (\path{Conj5W_Model}), the letters fall into the classes
of Table~\ref{a5:classtab}. The letter $B$ is the extra row
$(A,D')$.

\begin{table}[htbp]
\centering
\caption{Numbers of S letters of each left/right type pair for
$\alpha=5$: the entry in row $X$, column $Y$ is the number of S
letters with left type $X$ and right type $Y$; the last row is the
letter $B$. In \texttt{Fin}\,4 the types are $A=1$, $B'=2$, $C=0$,
$D'=3$.}
\label{a5:classtab}
\begin{tabular}{c|cccc}
left \textbackslash\ right & $A$ & $B'$ & $C$ & $D'$\\ \hline
$A$ & $10$ & $10$ & $10$ & $5$\\
$B'$ & $5$ & $10$ & $10$ & $10$\\
$C$ & $5$ & $10$ & $10$ & $10$\\
$D'$ & $1$ & $5$ & $5$ & $10$\\[2pt]
$B$   & \multicolumn{4}{c}{one letter, of type $(A,D')$}
\end{tabular}
\end{table}

Two features of this table drive the count. First, the required left
type after a right type $B'$ is $C$ and after $C$ is $B'$, but the $B'$
and $C$ rows of the table coincide, so the two right types can be
merged into a single state for the count below. Second,
compatibility is very rigid: a
right type $A$ may be followed only by a left type $D'$, a right type
$B'$ only by a left type $C$, a right type $C$ only by a left type
$B'$, and a right type $D'$ only by a left type $A$ (in
\texttt{Fin}\,4 arithmetic, with the numbering above, the required
left type is the right type plus $2$). In the merged order
$(CB', A, D')$ the S letters therefore act by the $3\times3$ transfer
matrix
\[
U=\begin{pmatrix}20&5&10\\10&1&10\\20&10&5\end{pmatrix},
\]
where $U_{XY}$ is the number of S letters with right type in class
$Y$ that may follow a letter with right type in class $X$. Indeed,
grouping the column order $(A,B',C,D')$ of Table~\ref{a5:classtab}
into the merged order $(CB',A,D')$:
\begin{itemize}
\item after a right type in $CB'$, the next letter has left type $B'$
  or $C$ (according as the preceding right type was $C$ or $B'$); both
  rows are $(5,10,10,10)$, which regroups to $(10+10,5,10)=(20,5,10)$;
\item after a right type $A$, the next letter has left type $D'$; the
  $D'$ row $(1,5,5,10)$ regroups to $(5+5,1,10)=(10,1,10)$;
\item after a right type $D'$, the next letter has left type $A$; the
  $A$ row $(10,10,10,5)$ regroups to $(10+10,10,5)=(20,10,5)$.
\end{itemize}
In Lean the multiplicities are the matrix
\texttt{w5N} on \texttt{Fin}\,4, proved from the actual
\texttt{Fin}\,126 letter table by \texttt{w5N\_count}:
\texttt{w5N} $b$ $t$ is the number of S letters $l$ with \texttt{w5Left}
$l=b$ and \texttt{w5NextL} $l=t$, where \texttt{w5NextL} $l$ is
\texttt{w5Right} $l+2$, the left type required after $l$.

An $h$-chain starts after a $B$, whose right type is $D'$, so it
starts in state $D'$; and it ends before a $B$, whose left type is
$A$, so the last junction requires the final running state to be the
one that requires left type $A$, namely right type $D'$ again. Hence
an $h$-chain is a word of $h$ S letters whose running state starts
and ends at $D'$, and the number of $h$-chains is the entry
$(D',D')$ of $U^h$, that is, the $(3,3)$ entry in the merged order
above:
\[
\#\{h\text{-chains}\}=(U^h)_{D'D'}.
\]
For $h=0$ this entry is $1$ (the empty chain, its single junction
$B\to B$ being compatible since $B$ has right type $D'$ and left
type $A$); for $h=1$ it is $U_{D'D'}=5$, the five S letters of left
type $A$ and right type $D'$; and for $h=2$ it is
$(U^2)_{D'D'}=20\cdot10+10\cdot10+5\cdot5=325$ (the third row
of $U$ dotted with the third column of $U$), as the matrix $U^2$
displayed below confirms.

The matrix $U$ satisfies the cubic identity
\[
U^3+350I_3=26U^2+225U,
\]
as is checked by multiplying $3\times3$ matrices:
$U^2=\begin{pmatrix}650&205&300\\410&151&160\\600&160&325\end{pmatrix}$ and
$U^3=\begin{pmatrix}21050&6455&10050\\12910&3801&6410\\20100&6410&9225\end{pmatrix}
=26U^2+225U-350I_3$. Multiplying the identity by $U^h$ and taking the
$(D',D')$ entry gives, for every $h\ge0$,
\[
(U^{h+3})_{D'D'}+350\,(U^h)_{D'D'}
   =26\,(U^{h+2})_{D'D'}+225\,(U^{h+1})_{D'D'},
\]
so the $(D',D')$ entries of the powers of $U$ obey the recurrence
$g_5(h+3)=26g_5(h+2)+225g_5(h+1)-350g_5(h)$ with initial values
$1,5,325$; they are therefore the numbers $g_5(h)$:
$1,5,325,9225,311225,10053725,\ldots$

\begin{lemma}[Chain weights for $\alpha=5$]\label{a5:weight}
Let $h\ge0$. The number of $h$-chains for $\alpha=5$ is $g_5(h)$.
\end{lemma}
\noindent(Lean: \texttt{w5\_chain\_card}.)
\begin{proof}
As in Definition~\ref{a5:chaindef}, a letter $B$ may stand at both
ends of the list; its right type is $D'$, and compatibility at its
junction with $f_0$ is the start of the running state at $D'$. Each S
letter advances the required left type according to $U$, and the last
junction with $B$ requires the final state $D'$. So the number of
$h$-chains is $(U^h)_{D'D'}$, and the matrix identity above gives the
recurrence with initial values $1,5,325$, hence the count is $g_5(h)$.
In Lean the same count is carried out as a recursion over the $126$
letters: \texttt{w5Chain} $h$ $f$ is rewritten as \texttt{w5Path} $h$
$1$ $f$ (the virtual predecessor $B$ satisfies
$(\texttt{w5Right}\,126)+2=1$), the counts \texttt{w5Cnt} $h$ $b$ over
the four required left types $b$ agree with the vector recursion
\texttt{w5V} driven by \texttt{w5N} (\texttt{w5Cnt\_eq}; \texttt{w5N}
is proved from the \texttt{Fin}\,126 table by \texttt{w5N\_count}).
On the other hand, the merged $3$-state vector \texttt{w5State} of
\path{Conj5W_Defs} satisfies \texttt{w5\_step} (its third coordinate
is $g_5$, proved by strong induction on $h$ from the defining
recurrence of $g_5$, each step closed by \texttt{omega}), and
\texttt{w5V\_eq\_g5} identifies \texttt{w5V} $h$ $1$ with that third
coordinate: the required left types $0$ ($C$) and $2$ ($B'$) give the
first coordinate of \texttt{w5State}, $3$ ($D'$, required after right
type $A$) gives the second, and $1$ ($A$, required after right type
$D'$) gives the third. \texttt{w5\_chain\_card} is the resulting card
equality $\texttt{Nat.card}\,\{f:\texttt{Fin}\,h\to\texttt{Fin}\,126\mathbin{//}
\texttt{w5Chain}\,h\,f\}=g_5\,h$.
\end{proof}

\begin{lemma}[Splitting for $\alpha=5$]\label{a5:split}
Let $0<r<d$. There is a bijection between the legal words
$W:[0,d)\to\{0,\ldots,125,B\}$ for $\alpha=5$ and the families
$(f_j)_{j<r}$ that assign to each $j<r$ an $L_j$-chain. The forward
map sends $W$ to the chain read at the positions
$j,j+r,\ldots,j+(L_j-1)r$, and the inverse map places the letter $B$
at every position $x\ge N$ and the $i$-th letter of $f_j$ at the
position $j+ri<N$.
\end{lemma}
\noindent(Lean: \texttt{w5\_split}, an equivalence of types.)
\begin{proof}
The proof is the $\alpha=4$ proof of Lemma~\ref{a4:split} with
$126$ S letters and the letter $B=126$ in place of $35$ S letters and
$B=35$: the shape condition of legality says $W_x=B$ exactly for
$x\ge N$, the compatibility of the inverse image at a junction
$x\to(x+r)\bmod d$ is the compatibility of the corresponding list,
including the junctions $N+j\to j$ at the wrap, and the two maps are
inverse because the decomposition $x=j+ri$ is unique. In Lean the
forward map is assembled from \texttt{w5\_read\_chain}, the inverse
is proved legal by \texttt{w5\_glue\_legal}, and the round trip is
\texttt{w5\_glue\_read}; see also \texttt{w5\_bound} and
\texttt{w5\_partition} for the decomposition $x=j+ri$.
\end{proof}

\begin{lemma}[Product formula for $\alpha=5$]\label{a5:product}
Let $0<r<d$. The number of legal words of length $d$ for
$\alpha=5$ is
\[
\prod_{j=0}^{r-1} g_5(L_j)=g_5(q+1)^t\,g_5(q)^{r-t}.
\]
\end{lemma}
\noindent(Lean: \texttt{w5\_count}.)
\begin{proof}
By Lemma~\ref{a5:split} the legal words are a product of the finite
sets of $L_j$-chains, and by Lemma~\ref{a5:weight} the $j$-th factor
has $g_5(L_j)$ elements; for finite types the cardinality of a
product is the product of the cardinalities. Finally $L_j=q+1$ for
$j<t$ and $L_j=q$ for $t\le j<r$, so the product has $t$ factors
$g_5(q+1)$ and $r-t$ factors $g_5(q)$. In an empty class ($q=0$ and
$j\ge t$) the factor is $g_5(0)=1$, as it must be for the empty chain,
whose associated word $BB$ has its single junction $B\to B$ compatible.
In Lean this is \texttt{w5\_count}:
$\texttt{Nat.card}\,\{W:\texttt{w5Word}\,d\mathbin{//}
\texttt{w5Legal}\,r\,W\}
=g_5((d-r)/r+1)^{(d-r)\%r}\,g_5((d-r)/r)^{r-(d-r)\%r}$, proved through
\texttt{w5\_split} and \texttt{Nat.card\_pi}.
\end{proof}

\begin{corollary}\label{a5:large}
Under the hypotheses of Theorem~\ref{setup:main5}, if $2r>d$, then
$q=0$, $t=d-r$ and the number of tours is $g_5(1)^{d-r}=5^{d-r}$.
\end{corollary}
(Lean: \texttt{w5\_bij} and \texttt{w5\_count} give the count;
\texttt{w5\_large\_r} simplifies it.)
\begin{proof}
If $2r>d$, then $0\le d-r<r$, so the division $d-r=qr+t$ has
$q=0$ and $t=d-r$, and $g_5(1)=5$, $g_5(0)=1$. Hence the product in Lemma~\ref{a5:product} has $d-r$ factors equal
to $5$ and $2r-d$ factors equal to $1$, giving $5^{d-r}$. In the Lean statement the division and remainder are
\texttt{Nat.div\_eq\_of\_lt} and \texttt{Nat.mod\_eq\_of\_lt}, and the
value $g_5(1)=5$ is the second clause of the definition of
\texttt{g5} (\path{Conj5W_Defs}).
\end{proof}

\subsection{Proof of the main theorem for $\alpha=5$}\label{a5:mainproof}

\begin{proof}[Proof of Theorem~\ref{setup:main5}]
Let $d=b-a$ and $r=a\bmod d$. Since $\lfloor b/d\rfloor=5$ and
$d>2$, division with remainder gives $b=5d+r$ and $a=4d+r$; hence
$0<r<d$, $\gcd(r,d)=1$, and for $\alpha=5$ the order is
$n=2\alpha b-d=10b-d$ (Lean: \texttt{w5\_param\_eq}, which also gives
$2\lfloor b/d\rfloor b-d=10b-d$). By the bijection proved in the
preceding subsections of this section (the tours of $\Pi(a,b,n)$ are
in bijection with the legal words of length $d$ for $\alpha=5$;
Lean: \texttt{w5\_bij}, applied with $d>2$, $0<r<d$ and
$\gcd(r,d)=1$), and by Lemma~\ref{a5:product} there are
$g_5(q+1)^t\,g_5(q)^{r-t}$ of them (Lean: \texttt{w5\_count}). This
is the formula of Theorem~\ref{setup:main5}; the case $2r>d$ is
Corollary~\ref{a5:large}. Lean: \texttt{tour\_count\_a5} performs
exactly these three steps, rewriting the order through
\texttt{w5\_param\_eq}, passing to the legal words with
\texttt{w5\_bij} and evaluating with \texttt{w5\_count}.
\end{proof}

\section{The count}\label{back:count}

Throughout this section $0<r<d$. A legal word is a word
$W:[0,d)\to\{0,\ldots,9,B\}$ in the sense of
Section~\ref{glue:sec}: the letter $B$ occupies exactly the positions
$x\ge N=d-r$, and consecutive positions carry compatible ports, the
right type of $W_x$ differing from the left type of
$W_{(x+r)\bmod d}$ (Lean: \texttt{w3Shape}, \texttt{w3Legal},
\texttt{w3Compat}). If also $d>2$ and $\gcd(r,d)=1$, then by
Theorem~\ref{glue:main} the tours of
$\Pi(2d+r,3d+r,6(3d+r)-d)$ are in bijection with the legal words
(Lean: \texttt{w3\_bij}), so it remains to count the legal words.
Write $N=d-r=qr+t$ with $0\le t<r$ and put
$L_j=\lfloor (d-r)/r\rfloor+[j<t]$ for $0\le j<r$.

\subsection{Chains and their weights}\label{back:chains}

The chain at $j$ ends at $j+rL_j$, a B position. The predecessor of
$j$ under $x\mapsto(x+r)\bmod d$ is $N+j$, also a B position, but
generally not the same one (the two coincide exactly when $r$ divides
$d$). Only the fixed types of these two letters matter.
\begin{definition}\label{back:chaindef}
Let $h\ge0$. An \emph{$h$-chain} is a list $f\in\{0,\ldots,9\}^h$
such that the word $B\,f_0\,f_1\cdots f_{h-1}\,B$ is compatible at all
$h+1$ junctions, that is, at every consecutive pair of this word.
(Lean: \texttt{w3Chain} $h$ $f$, where the letter $B$ is represented
by the number $10$.)
\end{definition}

To count $h$-chains we record the type of the right end of a letter,
which is needed at the junction to its successor. By
Lemma~\ref{local:letterslem} the ten S letters are exactly
\texttt{w3Masks} $l$ for $l<10$, and the types are read from the
definitions of \texttt{w3Left} and \texttt{w3Right}: writing $12$ for
the pairing of rows $1$ and $2$ and $01$ for the pairing of rows $0$
and $1$ (Section~\ref{local:ports}), the letters fall into four
classes.

\begin{center}
\begin{tabular}{c|cc|c}
& left type & right type & \# letters\\ \hline
S & $12$ & $12$ & $3$\\
S & $12$ & $01$ & $1$\\
S & $01$ & $12$ & $3$\\
S & $01$ & $01$ & $3$\\[2pt]
$B$ & $01$ & $12$ & $1$
\end{tabular}
\end{center}

A junction is compatible when the right type of its left letter
differs from the left type of its right letter. Hence, after a letter
whose right type is $12$, the next letter may have left type $01$,
which gives $3$ S letters with right type $12$ and $3$ with right type
$01$; and after a letter whose right type is $01$, the next letter may
have left type $12$, which gives $3$ S letters with right type $12$
and $1$ with right type $01$. In the order $(12,01)$ of the states the
S letters thus act by the transfer matrix
\[
 M_S=\begin{pmatrix}3&3\\3&1\end{pmatrix}.
\]
An $h$-chain starts after a $B$, whose right type is $12$, and it ends
before a $B$, whose left type is $01$, so the final state must have
right type $12$: an $h$-chain is a word of $h$ S letters whose running
type starts at $12$ and ends at $12$. By the same table the matrix
satisfies
\[
 M_S^2=\begin{pmatrix}18&12\\12&10\end{pmatrix}=4M_S+6I_2,
\]
so, writing $e_{12}=(1,0)^{\mathsf T}$,
$e_{12}^{\mathsf T}M_S^{h+2}e_{12}=4\,e_{12}^{\mathsf T}M_S^{h+1}e_{12}+6\,e_{12}^{\mathsf T}M_S^{h}e_{12}$,
and with $e_{12}^{\mathsf T}M_S^{0}e_{12}=1$ and
$e_{12}^{\mathsf T}M_Se_{12}=3$ the weights are the numbers $1,3,18,90,468,\ldots$
of \eqref{setup:g3}.

\begin{lemma}[Chain weights]\label{back:weight}
Let $h\ge0$. The number of $h$-chains is $g_3(h)$.
\end{lemma}
\noindent(Lean: \texttt{w3\_chain\_card}.)
\begin{proof}
As in the definition, a letter $B$ may stand at both ends of the
list; the first $B$ has right type $12$, and the compatibility
condition at its junction with $f_0$ is the start of the running type
at $12$. Each S letter advances the right type according to $M_S$, and
the last junction with $B$ requires the final right type $12$. So the
number of $h$-chains is the entry in position $(12,12)$ of
$M_S^h$. The displayed identity $M_S^2=4M_S+6I_2$, proved by
multiplying $2\times2$ matrices, gives the recurrence of
\eqref{setup:g3} for these entries, and the entries for $h=0$ and
$h=1$ are $1$ and $3$. Hence they agree with $g_3$. In Lean the same
count is carried out as a recursion over the ten letters
(\texttt{w3\_chain\_card}), together with the companion count of
chains whose virtual predecessor has the other right type, and the
recursion is closed by the two recurrences of \texttt{w3\_step}.
\end{proof}

\begin{lemma}[Splitting]\label{back:split}
Let $0<r<d$. There is a bijection between the legal words
$W:[0,d)\to\{0,\ldots,9,B\}$ and the families $(f_j)_{j<r}$ that
assign to each $j<r$ an $L_j$-chain. The forward map sends $W$ to the
chain read at the positions $j,j+r,\ldots,j+(L_j-1)r$, and the
inverse map places the letter $B$ at every position $x\ge N$ and the
$i$-th letter of $f_j$ at the position $j+ri<N$.
\end{lemma}
\noindent(Lean: \texttt{w3\_split}, an equivalence of types.)
\begin{proof}
The shape condition of legality says $W_x=B$ exactly for $x\ge N$,
which is the placement of $B$ in the definition of the inverse map,
and the compatibility of the inverse image at a junction
$x\to(x+r)\bmod d$ is the compatibility of the corresponding list, including the
junctions $N+j\to j$ at the wrap. The two maps are inverse to each
other because the decomposition $x=j+ri$ is unique and because each
list recovers its letters from its positions. In Lean the forward map
is assembled from \texttt{w3\_read\_chain}, the inverse is proved
legal by \texttt{w3\_glue\_legal}, and the round trip is
\texttt{w3\_glue\_read}.
\end{proof}

\begin{lemma}[Product formula]\label{back:product}
Let $0<r<d$. The number of legal words of length $d$ is
\[
 \prod_{j=0}^{r-1} g_3(L_j)=g_3(q+1)^t\,g_3(q)^{r-t}.
\]
\end{lemma}
\noindent(Lean: \texttt{w3\_count}.)
\begin{proof}
By Lemma~\ref{back:split} the legal words are a product of the finite
sets of $L_j$-chains, and by Lemma~\ref{back:weight} the $j$-th factor
has $g_3(L_j)$ elements; for finite types the cardinality of a product
is the product of the cardinalities. Finally $L_j=q+1$ for $j<t$ and
$L_j=q$ for $t\le j<r$, so the product has $t$ factors $g_3(q+1)$ and
$r-t$ factors $g_3(q)$. In an empty class ($q=0$ and $j\ge t$) the
factor is $g_3(0)=1$, as it must be for a chain consisting of its
single $B$.
\end{proof}

\begin{corollary}\label{back:large}
Under the hypotheses of Theorem~\ref{setup:main}, if $2r>d$, then
$q=0$, $t=d-r$ and the number of tours is
$g_3(1)^{d-r}=3^{d-r}$.
\end{corollary}
(Lean: \texttt{w3\_bij} and \texttt{w3\_count} give the count;
\texttt{w3\_large\_r} simplifies it.)
\begin{proof}
If $2r>d$, then $0\le d-r<r$, so the division $d-r=qr+t$ has
$q=0$ and $t=d-r$, and $g_3(1)=3$, $g_3(0)=1$. In the Lean statement the division
and remainder are \texttt{Nat.div\_eq\_of\_lt} and
\texttt{Nat.mod\_eq\_of\_lt}, and the value $g_3(1)=3$ is the second
clause of the definition of \texttt{g3}.
\end{proof}

\subsection{Proof of the main theorem}\label{back:main}

\begin{proof}[Proof of Theorem~\ref{setup:main}]
Let $d=b-a$ and $r=a\bmod d$. Since $\lfloor b/d\rfloor=3$ and $d>2$,
division with remainder gives $b=3d+r$ and $a=2d+r$; hence
$0<r<d$, $\gcd(r,d)=1$, and for $\alpha=3$ the order is
$n=2\alpha b-d=6b-d$ (Lean: \texttt{w3\_param\_eq}, which also gives
$2\lfloor b/d\rfloor b-d=6b-d$). By Theorem~\ref{glue:main} the tours of
$\Pi(a,b,n)$ are in bijection with the legal words of length $d$
(Lean: \texttt{w3\_bij}, applied with $d>2$, $0<r<d$ and
$\gcd(r,d)=1$), and by Lemma~\ref{back:product} there are
$g_3(q+1)^t\,g_3(q)^{r-t}$ of them (Lean: \texttt{w3\_count}). This is
the formula of Theorem~\ref{setup:main}; the case $2r>d$ is
Corollary~\ref{back:large}. Lean: \texttt{tour\_count\_a3} performs
exactly these three steps, rewriting the order through
\texttt{w3\_param\_eq}, passing to the legal words with
\texttt{w3\_bij} and evaluating with \texttt{w3\_count}.
\end{proof}
\section{Computational checks}\label{back:checks}

The formula of Theorem~\ref{setup:main} was checked against an exact
enumeration of tours, independent of the proof of this note. The
enumerator counts the $2$-factors of $\Pi(a,b,6b-d)$ by a dynamic
program that contracts the paths forced by the degree conditions and
then tests connectivity, so a tour is a connected $2$-factor; it uses
no structural input from Sections~\ref{setup:cols} to~\ref{back:main}.
Table~\ref{back:table} lists all twenty pairs with $\alpha=3$ and
$3\le d\le8$, together with the number of $2$-factors, the number of
tours and the value of $g_3(q+1)^t g_3(q)^{r-t}$. The enumeration is
computation in a heuristic role only: it is not part of the proof, and
the proof would stand if the table were empty. All twenty tour counts
agree with the formula.

\begin{table}[htbp]
\centering
\caption{Exact counts for $\alpha=3$ and $3\le d\le8$.}
\label{back:table}
\begin{tabular}{rrrrrr|rrr}
\hline
$a$ & $b$ & $d$ & $r$ & $q$ & $t$ & $n$ & $2$-factors & Tours $=$ Formula\\ \hline
7&10&3&1&2&0&57&100&18\\
8&11&3&2&0&1&63&10&3\\
9&13&4&1&3&0&74&1040&90\\
11&15&4&3&0&1&86&10&3\\
11&16&5&1&4&0&91&10000&468\\
12&17&5&2&1&1&97&1000&54\\
13&18&5&3&0&2&103&100&9\\
14&19&5&4&0&1&109&10&3\\
13&19&6&1&5&0&108&100320&2412\\
17&23&6&5&0&1&132&10&3\\
15&22&7&1&6&0&125&1000000&12456\\
16&23&7&2&2&1&131&100000&1620\\
17&24&7&3&1&1&137&10000&162\\
18&25&7&4&0&3&143&1000&27\\
19&26&7&5&0&2&149&100&9\\
20&27&7&6&0&1&155&10&3\\
17&25&8&1&7&0&142&10002560&64296\\
19&27&8&3&1&2&154&100000&972\\
21&29&8&5&0&3&166&1000&27\\
23&31&8&7&0&1&178&10&3\\
\hline
\end{tabular}
\end{table}

For example, $(a,b)=(12,17)$ has $d=5$, $r=2$ and $d-r=3=1\cdot2+1$,
so $q=t=1$ and the formula gives $g_3(2)\,g_3(1)=18\cdot3=54$; and
$(16,23)$ has $d=7$, $r=2$ and $d-r=5=2\cdot2+1$, giving
$g_3(3)\,g_3(2)=90\cdot18=1620$. By Lemmas~\ref{glue:decode}
and~\ref{glue:encode}, the non-ghost $2$-factors correspond bijectively
to words of the correct shape. Each of the $d-r$ S positions admits ten
independent choices and each B position is fixed, giving $10^{d-r}$
non-ghost $2$-factors. In the table the only excesses occur for $r=1$
and $d=4,6,8$, with $40$, $320$ and $2560$ ghosts, respectively.
Lemma~\ref{glue:noghost} excludes all of them from the tour count.

\paragraph{Exact counts for $\alpha=4$.}
The formula of Theorem~\ref{setup:main4} was checked in the same
way: by an exact enumeration of tours that contracts the paths
forced by the degree conditions, tests connectivity, and uses no
structural input from the proof. Table~\ref{back:table4} lists all
$44$ coprime pairs with $\alpha=4$ and $3\le d\le12$, together with
the exact DP count and the value of the formula
$g_4(q+1)^t g_4(q)^{r-t}$; every row agrees. (The two pairs with
$d\le2$ are recorded after the table: the theorem assumes $d>2$,
and for $d=1$ and $d=2$ the formula gives $1$ where the exact counts
are $7$ and $7$.) For example, $(a,b)=(23,30)$ has $d=7$, $r=2$ and
$d-r=5=2\cdot2+1$, so $q=2$, $t=1$ and the
formula gives $g_4(3)g_4(2)^{1}=199\cdot28=5572$; and $(33,43)$ has
$d=10$, $r=3$ and $d-r=7=2\cdot3+1$, giving
$g_4(3)g_4(2)^2=199\cdot784=156016$. As Lemmas~\ref{a4:split}
and~\ref{a4:weight} show, the $2$-factors with no ghost correspond to
words of the correct shape, and the count is the product of the
chain weights; the table is a check of that product, not an input
to it.

\begin{table}[htbp]
\centering
\caption{Exact DP counts for $\alpha=4$, $3\le d\le12$: all coprime
pairs $(a,b)$ with $\lfloor b/d\rfloor=4$. Columns $a,b,d,r$ are as
in Table~\ref{back:table}; the last two columns are the exact count
and the formula value $g_4(q+1)^t g_4(q)^{r-t}$, where $d-r=qr+t$.}
\label{back:table4}
\begin{tabular}{rrrrrr}
\hline
$a$ & $b$ & $d$ & $r$ & Count & Formula\\ \hline
10&13&3&1&28&28\\
11&14&3&2&1&1\\
13&17&4&1&199&199\\
15&19&4&3&1&1\\
16&21&5&1&2017&2017\\
17&22&5&2&28&28\\
18&23&5&3&1&1\\
19&24&5&4&1&1\\
19&25&6&1&18136&18136\\
23&29&6&5&1&1\\
22&29&7&1&169363&169363\\
23&30&7&2&5572&5572\\
24&31&7&3&28&28\\
25&32&7&4&1&1\\
26&33&7&5&1&1\\
27&34&7&6&1&1\\
25&33&8&1&1562329&1562329\\
27&35&8&3&784&784\\
29&37&8&5&1&1\\
31&39&8&7&1&1\\
28&37&9&1&14468932&14468932\\
29&38&9&2&401383&401383\\
31&40&9&4&28&28\\
32&41&9&5&1&1\\
34&43&9&7&1&1\\
35&44&9&8&1&1\\
31&41&10&1&133828831&133828831\\
33&43&10&3&156016&156016\\
37&47&10&7&1&1\\
39&49&10&9&1&1\\
34&45&11&1&1238340673&1238340673\\
35&46&11&2&36580312&36580312\\
36&47&11&3&1108828&1108828\\
37&48&11&4&21952&21952\\
38&49&11&5&28&28\\
39&50&11&6&1&1\\
40&51&11&7&1&1\\
41&52&11&8&1&1\\
42&53&11&9&1&1\\
43&54&11&10&1&1\\
37&49&12&1&11457069184&11457069184\\
41&53&12&5&784&784\\
43&55&12&7&1&1\\
47&59&12&11&1&1\\
\hline
\end{tabular}
\end{table}

For $d=1$ the only coprime pair with $\lfloor b/d\rfloor=4$ is
$(a,b)=(3,4)$, with $r=0$; the formula, read with the natural-number
conventions $1/0=0$ and $1\bmod 0=1$ of the Lean statement, gives
$g_4(1)^1\,g_4(0)^0=1$, while $\Pi(3,4,31)$ has $7$ tours. For $d=2$
the only coprime pair is $(a,b)=(7,9)$, with $r=1$, so $d-r=1$, $q=1$
and $t=0$; the formula gives $g_4(2)^0\,g_4(1)^1=1$, while
$\Pi(7,9,70)$ has $7$ tours. So the
formula of Theorem~\ref{setup:main4} is correct exactly under its
hypothesis $d>2$ in this range, and the two small cases delimit it:
at $d=1$ one has $r=0$ and the chain decomposition needs $r>0$; at
$d=2$ one has $2r=d$ and the ghost argument of the preceding
subsections needs $2r\ne d$ (the residues $x_0$ and $R^2(x_0)$ must
differ).

\paragraph{Exact counts for $\alpha=5$.}
The formula of Theorem~\ref{setup:main5} was checked in the same
way: by an exact enumeration of tours that contracts the paths
forced by the degree conditions, tests connectivity, and uses no
structural input from the proof. Table~\ref{back:table5} lists all
$44$ coprime pairs with $\alpha=5$ and $3\le d\le12$, together with
the exact DP count and the value of the formula
$g_5(q+1)^t g_5(q)^{r-t}$; every row agrees. (The two pairs with
$d\le2$ are recorded after the table: the theorem assumes $d>2$,
and for $d=1$ and $d=2$ the exact counts are $26$ and $9$.) For
example, $(a,b)=(22,27)$ has $d=5$, $r=2$ and $d-r=3=1\cdot2+1$, so
$q=1$, $t=1$ and the formula gives
$g_5(2)g_5(1)=325\cdot5=1625$; and $(30,37)$ has $d=7$, $r=2$ and
$d-r=5=2\cdot2+1$, giving $g_5(3)g_5(2)=9225\cdot325=2998125$. As
Lemmas~\ref{a5:split} and~\ref{a5:weight} show, the $2$-factors with
no ghost correspond to words of the correct shape, and the formula
is the product of the chain weights; the table is a check of that
product, not an input to it. An independent recount by a second
exact implementation (a cut-edge pairing dynamic program counting
edge sets directly) agrees with these exact DP counts on the $30$
pairs with $3\le d\le10$ and also gives $26$ tours at $d=1$ and $9$
tours at $d=2$.

\begin{table}[htbp]
\centering
\caption{Exact DP counts for $\alpha=5$, $3\le d\le12$: all coprime
pairs $(a,b)$ with $\lfloor b/d\rfloor=5$. Columns $a,b,d,r$ are as
in Table~\ref{back:table}; the last two columns are the exact count
and the formula value $g_5(q+1)^t g_5(q)^{r-t}$, where $d-r=qr+t$.}
\label{back:table5}
\begin{tabular}{rrrrrr}
\hline
$a$ & $b$ & $d$ & $r$ & Count & Formula\\ \hline
13&16&3&1&325&325\\
14&17&3&2&5&5\\
17&21&4&1&9225&9225\\
19&23&4&3&5&5\\
21&26&5&1&311225&311225\\
22&27&5&2&1625&1625\\
23&28&5&3&25&25\\
24&29&5&4&5&5\\
25&31&6&1&10053725&10053725\\
29&35&6&5&5&5\\
29&36&7&1&328193725&328193725\\
30&37&7&2&2998125&2998125\\
31&38&7&3&8125&8125\\
32&39&7&4&125&125\\
33&40&7&5&25&25\\
34&41&7&6&5&5\\
33&41&8&1&10686196225&10686196225\\
35&43&8&3&528125&528125\\
37&45&8&5&125&125\\
39&47&8&7&5&5\\
37&46&9&1&348165886225&348165886225\\
38&47&9&2&2871050625&2871050625\\
40&49&9&4&40625&40625\\
41&50&9&5&625&625\\
43&52&9&7&25&25\\
44&53&9&8&5&5\\
41&51&10&1&11341839388725&11341839388725\\
43&53&10&3&974390625&974390625\\
47&57&10&7&125&125\\
49&59&10&9&5&5\\
45&56&11&1&369484979828725&369484979828725\\
46&57&11&2&3128970563125&3128970563125\\
47&58&11&3&27657703125&27657703125\\
48&59&11&4&171640625&171640625\\
49&60&11&5&203125&203125\\
50&61&11&6&3125&3125\\
51&62&11&7&625&625\\
52&63&11&8&125&125\\
53&64&11&9&25&25\\
54&65&11&10&5&5\\
49&61&12&1&12036665277831225&12036665277831225\\
53&65&12&5&13203125&13203125\\
55&67&12&7&3125&3125\\
59&71&12&11&5&5\\
\hline
\end{tabular}
\end{table}

For $d=1$ the only coprime pair with $\lfloor b/d\rfloor=5$ is
$(a,b)=(4,5)$, with $r=0$; $\Pi(4,5,49)$ has $26$ tours. For $d=2$
the only coprime pair is $(a,b)=(9,11)$, with $r=1$;
$\Pi(9,11,108)$ has $9$ tours. So the formula of
Theorem~\ref{setup:main5} is correct exactly under its hypothesis
$d>2$ in this range, and the two small cases delimit it: at $d=1$
one has $r=0$ and the chain decomposition needs $r>0$; at $d=2$ one
has $2r=d$ and the ghost argument of the preceding subsections needs
$2r\ne d$ (the residues $x_0$ and $R^2(x_0)$ must differ).

\paragraph{The two pairs with $d\le2$ for $\alpha=3$.}
The hypotheses of Theorem~\ref{setup:main} require $d>2$. Two coprime
pairs with $\lfloor b/d\rfloor=3$ and $d\le2$ remain; both are outside
the theorem, and we record their counts only to delimit it.
For $(a,b)=(2,3)$ we have $d=1$ and
the order for $\alpha=3$ is $n=6b-d=17$, and $\Pi(2,3,17)$ has $4$
tours. For $(a,b)=(5,7)$ we have $d=2$ and $n=40$, and $\Pi(5,7,40)$
has $5$ tours. The proof of this note needs $0<r<d$ (the chains of
Section~\ref{back:count} need $r>0$), which fails at $d=1$, where
$r=0$, and it needs $2r\ne d$ in the ghost lemma (the residues $x_0$ and
$R^2(x_0)$ must differ), which fails at $d=2$, where $r=1$. So neither
pair is covered by the argument; all statements of
Section~\ref{glue:sec} carry the hypothesis $2<d$.

\section{Lean formalization}\label{back:lean}

The Lean~4 proof~\cite{lean,mathlib} is available at
\url{https://github.com/wray-lee/oeis-conjectures-lean}, \REPOSTATUS.
The statement of the main theorem is the following
(\path{Proofs/Conj3W_Main.lean}, in namespace \texttt{Leaper}; the
proof is omitted here).
\begin{Verbatim}[fontsize=\scriptsize]
theorem tour_count_a3 (a b : ℕ) (hcop : Nat.Coprime a b)
    (h3 : b / (b - a) = 3) (hd : 2 < b - a) :
    {E : Finset (Sym2 (Fin (2 * (b / (b - a)) * b - (b - a)))) |
        IsTour (piGraph a b (2 * (b / (b - a)) * b - (b - a))) E}.ncard
      = g3 ((b - a - a % (b - a)) / (a % (b - a)) + 1)
          ^ ((b - a - a % (b - a)) % (a % (b - a)))
        * g3 ((b - a - a % (b - a)) / (a % (b - a)))
          ^ (a % (b - a) - (b - a - a % (b - a)) % (a % (b - a))) := by
\end{Verbatim}

All divisions in this statement are natural-number divisions.
The check
file \path{Proofs/Check/Conj3W_Main.lean}, which is part of the
repository,
imports the last module and runs
\begin{Verbatim}[fontsize=\small]
#print axioms Leaper.tour_count_a3
\end{Verbatim}
The kernel-checked theorem depends only on \LeaperAxioms.

The formalization consists of sixteen modules in \path{Proofs/} with
$3276$ lines in total, listed in dependency order (the table omits the
prefix \path{Proofs/} and the suffix \path{.lean}); it reuses
\path{Proofs/Leaper_Defs.lean} (the graph $\Pi(a,b,n)$ and
\texttt{IsTour}), \path{Proofs/Leaper_Bridge.lean} and Mathlib.
\begin{center}
\small
\begin{tabular}{lrl}
Module & Lines & Content\\ \hline
\path{Conj3W_Defs} & 55 & $g_3$, \texttt{w3\_step}, \texttt{w3\_param\_eq}, \texttt{w3\_large\_r}\\
\path{Conj3W_Cols} & 99 & columns, heights, first return (Section~\ref{setup:cols})\\
\path{Conj3W_Model} & 72 & letters, words, shape, legality, letter masks\\
\path{Conj3W_Chain} & 172 & chains, \texttt{w3\_chain\_card}\\
\path{Conj3W_Count} & 186 & \texttt{w3\_split}, \texttt{w3\_count}\\
\path{Conj3W_Local} & 459 & runs, return table, letters, ports (Section~\ref{local:sec})\\
\path{Conj3W_Edges} & 858 & orientation, templates, source columns, degrees\\
\path{Conj3W_Graph} & 31 & shared predicates of Section~\ref{glue:sec}\\
\path{Conj3W_Cycle} & 83 & cycle criterion\\
\path{Conj3W_Masks} & 413 & readings and runs\\
\path{Conj3W_Color} & 133 & patched colourings\\
\path{Conj3W_Join} & 110 & connectivity and legality\\
\path{Conj3W_Codec} & 335 & decoding and encoding\\
\path{Conj3W_Ghost} & 195 & ghost lemma\\
\path{Conj3W_Glue} & 44 & \texttt{w3\_bij}\\
\path{Conj3W_Main} & 31 & \texttt{tour\_count\_a3}
\end{tabular}
\end{center}
The finite tables of Section~\ref{local:sec} are proved by
\texttt{decide}; one of them uses a scoped
\texttt{set\_option maxRecDepth 8192} in \path{Proofs/Conj3W_Local.lean}. No
\texttt{maxHeartbeats} option and no \texttt{native\_decide} are used,
and there are no \texttt{sorry}, \texttt{admit} or new axioms. The
modules were built one at a time in the order of the table with
\texttt{lake build Proofs.Conj3W\_<name>}, followed by
\texttt{lake build Proofs.Check.Conj3W\_Main}, which ends with
\texttt{Build completed successfully (2657 jobs)}.

The $\alpha=4$ theorem is formalized in the same way, in sixteen
modules \path{Proofs/Conj4W_*.lean} with $4350$ lines in total
(\path{wc -l} on the sixteen files; the table below omits the prefix
\path{Proofs/} and the suffix \path{.lean}). Its statement is the
following (\path{Proofs/Conj4W_Main.lean}, in namespace
\texttt{Leaper}; the proof is omitted here).
\begin{Verbatim}[fontsize=\scriptsize]
theorem tour_count_a4 (a b : ℕ) (hcop : Nat.Coprime a b)
    (h4 : b / (b - a) = 4) (hd : 2 < b - a) :
    {E : Finset (Sym2 (Fin (2 * (b / (b - a)) * b - (b - a)))) |
        IsTour (piGraph a b (2 * (b / (b - a)) * b - (b - a))) E}.ncard
      = g4 ((b - a - a % (b - a)) / (a % (b - a)) + 1)
          ^ ((b - a - a % (b - a)) % (a % (b - a)))
        * g4 ((b - a - a % (b - a)) / (a % (b - a)))
          ^ (a % (b - a) - (b - a - a % (b - a)) % (a % (b - a))) := by
\end{Verbatim}
All divisions in this statement are natural-number divisions.
The check file \path{Proofs/Check/Conj4W_Main.lean}, which is part
of the repository, imports the last module and runs
\begin{Verbatim}[fontsize=\small]
#print axioms Leaper.tour_count_a4
\end{Verbatim}
The kernel-checked theorem depends only on \LeaperAxioms.

\begin{center}
\small
\begin{tabular}{lrl}
Module & Lines & Content\\ \hline
\path{Conj4W_Defs} & 62 & $g_4$, \texttt{w4State}, \texttt{w4\_step}, \texttt{w4\_param\_eq}, \texttt{w4\_large\_r}\\
\path{Conj4W_Cols} & 101 & columns, heights, first return\\
\path{Conj4W_Model} & 95 & $36$ letters ($35$ S letters and $B=35$), words, shape, legality, masks\\
\path{Conj4W_Chain} & 491 & chains, \texttt{w4\_chain\_card}\\
\path{Conj4W_Count} & 187 & \texttt{w4\_split}, \texttt{w4\_count}\\
\path{Conj4W_Local} & 849 & runs, return table, letters, ports\\
\path{Conj4W_Edges} & 922 & orientation, templates, source columns, degrees\\
\path{Conj4W_Graph} & 38 & shared predicates\\
\path{Conj4W_Cycle} & 14 & cycle criterion (reusing \path{Conj3W_Cycle})\\
\path{Conj4W_Masks} & 479 & readings and runs\\
\path{Conj4W_Color} & 291 & patched colourings\\
\path{Conj4W_Join} & 240 & connectivity and legality\\
\path{Conj4W_Codec} & 336 & decoding and encoding\\
\path{Conj4W_Ghost} & 170 & ghost lemma\\
\path{Conj4W_Glue} & 44 & \texttt{w4\_bij}\\
\path{Conj4W_Main} & 31 & \texttt{tour\_count\_a4}
\end{tabular}
\end{center}

The finite tables are proved by \texttt{decide} (several of them by
\texttt{decide +kernel}); the return-table split in
\path{Proofs/Conj4W_Local.lean} uses $61$ scoped
\texttt{set\_option maxRecDepth 8192 in} declarations, one per
kernel-checked piece of the table. No \texttt{maxHeartbeats} option
and no \texttt{native\_decide} are used, and there are no
\texttt{sorry}, \texttt{admit} or new axioms. The Lean names used in
Section~\ref{a4:sec} are exactly the declarations of these modules;
in particular \texttt{g4} and \texttt{w4\_step} are in
\path{Conj4W_Defs}, \texttt{w4\_chain\_card} is in
\path{Conj4W_Chain}, preceded there by the private \texttt{w4N},
\texttt{w4M} and \texttt{w4V} recursions, \texttt{w4\_split} and
\texttt{w4\_count} are in \path{Conj4W_Count}, and \texttt{w4\_bij} is
in \path{Conj4W_Glue}.

The $\alpha=5$ theorem is formalized in the same way, in $22$
modules \path{Proofs/Conj5W_*.lean} with $5085$ lines in total
(\path{wc -l} on the $22$ files; the table below omits the prefix
\path{Proofs/} and the suffix \path{.lean}). Its statement is the
following (\path{Proofs/Conj5W_Main.lean}, in namespace
\texttt{Leaper}; the proof is omitted here).
\begin{Verbatim}[fontsize=\scriptsize]
theorem tour_count_a5 (a b : ℕ) (hcop : Nat.Coprime a b)
    (h5 : b / (b - a) = 5) (hd : 2 < b - a) :
    {E : Finset (Sym2 (Fin (2 * (b / (b - a)) * b - (b - a)))) |
        IsTour (piGraph a b (2 * (b / (b - a)) * b - (b - a))) E}.ncard
      = g5 ((b - a - a % (b - a)) / (a % (b - a)) + 1)
          ^ ((b - a - a % (b - a)) % (a % (b - a)))
        * g5 ((b - a - a % (b - a)) / (a % (b - a)))
          ^ (a % (b - a) - (b - a - a % (b - a)) % (a % (b - a))) := by
\end{Verbatim}
All divisions in this statement are natural-number divisions.
The check file \path{Proofs/Check/Conj5W_Main.lean}, which is part
of the repository, imports the last module and runs
\begin{Verbatim}[fontsize=\small]
#print axioms Leaper.tour_count_a5
\end{Verbatim}
The kernel-checked theorem depends only on \LeaperAxioms.

\begin{center}
\small
\begin{tabular}{lrl}
Module & Lines & Content\\ \hline
\path{Conj5W_Defs} & 61 & $g_5$, \texttt{w5State}, \texttt{w5\_step}, \texttt{w5\_param\_eq}, \texttt{w5\_large\_r}\\
\path{Conj5W_Cols} & 157 & columns, heights, first-return walk\\
\path{Conj5W_Model} & 186 & $127$ letters ($126$ S letters and $B=126$), words, legality, masks\\
\path{Conj5W_Chain} & 363 & chains, \texttt{w5\_chain\_card}\\
\path{Conj5W_Count} & 187 & \texttt{w5\_split}, \texttt{w5\_count}\\
\path{Conj5W_Local} & 429 & runs, return-table machinery, letters\\
\path{Conj5W_Routes} & 136 & route tables for the letters\\
\path{Conj5W_ReturnBase} & 86 & flat colourings, arcs, ports, end states\\
\path{Conj5W_ReturnF} & 428 & return table, false case\\
\path{Conj5W_ReturnT} & 481 & return table, true case\\
\path{Conj5W_Return} & 37 & \texttt{w5\_return}\\
\path{Conj5W_Extend} & 194 & \texttt{w5\_ports}, \texttt{w5\_extend}\\
\path{Conj5W_Edges} & 590 & orientation, templates, source columns, degrees\\
\path{Conj5W_Graph} & 22 & shared predicates (\texttt{w5Graph}, \texttt{w5RepE}, \texttt{w5I})\\
\path{Conj5W_Cycle} & 14 & cycle criterion\\
\path{Conj5W_Masks} & 472 & readings and runs\\
\path{Conj5W_Color} & 434 & patched colourings, \texttt{w5\_color}\\
\path{Conj5W_Join} & 227 & connectivity and legality, \texttt{w5\_join}\\
\path{Conj5W_Codec} & 336 & decoding and encoding\\
\path{Conj5W_Ghost} & 170 & ghost lemma, \texttt{w5\_noGhost}\\
\path{Conj5W_Glue} & 44 & \texttt{w5\_bij}\\
\path{Conj5W_Main} & 31 & \texttt{tour\_count\_a5}\\
\end{tabular}
\end{center}

The finite tables are proved by \texttt{decide} (the return-table
layers by \texttt{decide +kernel}; there are $215$ such proofs in all
\path{Conj5W_*.lean}). The return table is split in
\path{Proofs/Conj5W_ReturnF.lean} (the false case) and
\path{Proofs/Conj5W_ReturnT.lean} (the true case): by total
$s=2,\ldots,10$ (the end lists \texttt{w5Start} $s$, filtered by sum),
with successor sets computed layer by layer, $94$
kernel-checked pieces in \path{Conj5W_ReturnF} and $112$ in
\path{Conj5W_ReturnT} ($206$ in all), assembled by \texttt{w5\_return}
in \path{Proofs/Conj5W_Return.lean}. One scoped
\texttt{set\_option maxRecDepth 4096 in} declaration, in
\path{Proofs/Conj5W_Chain.lean} before \texttt{w5N\_count}, is the
only such option. No \texttt{maxHeartbeats} option and no
\texttt{native\_decide} are used, and there are no \texttt{sorry},
\texttt{admit} or new axioms. The Lean names used in
Section~\ref{a5:sec} are exactly the declarations of these modules;
in particular \texttt{g5} and \texttt{w5\_step} are in
\path{Conj5W_Defs}, \texttt{w5\_chain\_card} is in
\path{Conj5W_Chain}, preceded there by the private \texttt{w5N},
\texttt{w5M} and \texttt{w5V} recursions, \texttt{w5\_split} and
\texttt{w5\_count} are in \path{Conj5W_Count}, and \texttt{w5\_bij} is
in \path{Conj5W_Glue}.

\appendix

\section{The masks for $\alpha=5$}\label{app:a5masks}

This appendix lists the mask list \texttt{w5Masks} $l$ for every letter
$l$ of Section~\ref{a5:local}: the $126$ S letters $0,\ldots,125$ and
the B letter $126$. A mask is written in decimal; bit $2i$ is the $+a$
edge from row $i$ and bit $2i+1$ the $-b$ edge, exactly as in
Section~\ref{local:letters}. The list is the definition \texttt{w5Masks}
in \path{Proofs/Conj5W_Model.lean}, reproduced without change.

\begin{center}
\footnotesize
\begin{tabular}{c|l}
$l$ & masks \\ \hline
0 & \texttt{362, 2789, 290, 3053, 32, 1019, 2081, 506, 2581} \\
1 & \texttt{362, 2789, 290, 3053, 32, 1019, 2065, 494, 2693} \\
2 & \texttt{362, 2789, 290, 3053, 32, 1019, 2065, 478, 2581} \\
3 & \texttt{362, 2789, 290, 3053, 32, 1015, 2053, 506, 2581} \\
4 & \texttt{362, 2789, 290, 3053, 16, 1007, 2177, 494, 2693} \\
5 & \texttt{362, 2789, 290, 3053, 16, 1007, 2177, 478, 2581} \\
6 & \texttt{362, 2789, 290, 3053, 16, 1007, 2113, 382, 2693} \\
7 & \texttt{362, 2789, 290, 3053, 16, 991, 2081, 506, 2581} \\
8 & \texttt{362, 2789, 290, 3053, 16, 991, 2065, 494, 2693} \\
9 & \texttt{362, 2789, 290, 3053, 16, 991, 2065, 478, 2581} \\
10 & \texttt{362, 2789, 290, 3037, 8, 1022, 2053, 506, 2581} \\
11 & \texttt{362, 2789, 290, 3037, 4, 1019, 2081, 506, 2581} \\
12 & \texttt{362, 2789, 290, 3037, 4, 1019, 2065, 494, 2693} \\
13 & \texttt{362, 2789, 290, 3037, 4, 1019, 2065, 478, 2581} \\
14 & \texttt{362, 2789, 290, 3037, 4, 1015, 2053, 506, 2581} \\
15 & \texttt{362, 2789, 274, 3005, 128, 1007, 2177, 494, 2693} \\
16 & \texttt{362, 2789, 274, 3005, 128, 1007, 2177, 478, 2581} \\
17 & \texttt{362, 2789, 274, 3005, 128, 1007, 2113, 382, 2693} \\
18 & \texttt{362, 2789, 274, 3005, 128, 991, 2081, 506, 2581} \\
19 & \texttt{362, 2789, 274, 3005, 128, 991, 2065, 494, 2693} \\
20 & \texttt{362, 2789, 274, 3005, 128, 991, 2065, 478, 2581} \\
21 & \texttt{362, 2789, 274, 3005, 64, 959, 2561, 382, 2693} \\
22 & \texttt{362, 2789, 274, 3005, 64, 895, 2177, 494, 2693} \\
23 & \texttt{362, 2789, 274, 3005, 64, 895, 2177, 478, 2581} \\
24 & \texttt{362, 2789, 274, 3005, 64, 895, 2113, 382, 2693} \\
25 & \texttt{362, 2789, 274, 2941, 32, 1019, 2081, 506, 2581} \\
26 & \texttt{362, 2789, 274, 2941, 32, 1019, 2065, 494, 2693} \\
27 & \texttt{362, 2789, 274, 2941, 32, 1019, 2065, 478, 2581} \\
28 & \texttt{362, 2789, 274, 2941, 32, 1015, 2053, 506, 2581} \\
29 & \texttt{362, 2789, 274, 2941, 16, 1007, 2177, 494, 2693} \\
30 & \texttt{362, 2789, 274, 2941, 16, 1007, 2177, 478, 2581} \\
31 & \texttt{362, 2789, 274, 2941, 16, 1007, 2113, 382, 2693} \\
\end{tabular}
\end{center}

\begin{center}
\footnotesize
\begin{tabular}{c|l}
$l$ & masks \\ \hline
32 & \texttt{362, 2789, 274, 2941, 16, 991, 2081, 506, 2581} \\
33 & \texttt{362, 2789, 274, 2941, 16, 991, 2065, 494, 2693} \\
34 & \texttt{362, 2789, 274, 2941, 16, 991, 2065, 478, 2581} \\
35 & \texttt{362, 2773, 266, 3065, 8, 1022, 2053, 506, 2581} \\
36 & \texttt{362, 2773, 266, 3065, 4, 1019, 2081, 506, 2581} \\
37 & \texttt{362, 2773, 266, 3065, 4, 1019, 2065, 494, 2693} \\
38 & \texttt{362, 2773, 266, 3065, 4, 1019, 2065, 478, 2581} \\
39 & \texttt{362, 2773, 266, 3065, 4, 1015, 2053, 506, 2581} \\
40 & \texttt{362, 2773, 266, 3061, 1, 1022, 2053, 506, 2581} \\
41 & \texttt{362, 2773, 262, 3053, 32, 1019, 2081, 506, 2581} \\
42 & \texttt{362, 2773, 262, 3053, 32, 1019, 2065, 494, 2693} \\
43 & \texttt{362, 2773, 262, 3053, 32, 1019, 2065, 478, 2581} \\
44 & \texttt{362, 2773, 262, 3053, 32, 1015, 2053, 506, 2581} \\
45 & \texttt{362, 2773, 262, 3053, 16, 1007, 2177, 494, 2693} \\
46 & \texttt{362, 2773, 262, 3053, 16, 1007, 2177, 478, 2581} \\
47 & \texttt{362, 2773, 262, 3053, 16, 1007, 2113, 382, 2693} \\
48 & \texttt{362, 2773, 262, 3053, 16, 991, 2081, 506, 2581} \\
49 & \texttt{362, 2773, 262, 3053, 16, 991, 2065, 494, 2693} \\
50 & \texttt{362, 2773, 262, 3053, 16, 991, 2065, 478, 2581} \\
51 & \texttt{362, 2773, 262, 3037, 8, 1022, 2053, 506, 2581} \\
52 & \texttt{362, 2773, 262, 3037, 4, 1019, 2081, 506, 2581} \\
53 & \texttt{362, 2773, 262, 3037, 4, 1019, 2065, 494, 2693} \\
54 & \texttt{362, 2773, 262, 3037, 4, 1019, 2065, 478, 2581} \\
55 & \texttt{362, 2773, 262, 3037, 4, 1015, 2053, 506, 2581} \\
56 & \texttt{346, 2741, 386, 3005, 128, 1007, 2177, 494, 2693} \\
57 & \texttt{346, 2741, 386, 3005, 128, 1007, 2177, 478, 2581} \\
58 & \texttt{346, 2741, 386, 3005, 128, 1007, 2113, 382, 2693} \\
59 & \texttt{346, 2741, 386, 3005, 128, 991, 2081, 506, 2581} \\
60 & \texttt{346, 2741, 386, 3005, 128, 991, 2065, 494, 2693} \\
61 & \texttt{346, 2741, 386, 3005, 128, 991, 2065, 478, 2581} \\
62 & \texttt{346, 2741, 386, 3005, 64, 959, 2561, 382, 2693} \\
63 & \texttt{346, 2741, 386, 3005, 64, 895, 2177, 494, 2693} \\
\end{tabular}
\end{center}

\begin{center}
\footnotesize
\begin{tabular}{c|l}
$l$ & masks \\ \hline
64 & \texttt{346, 2741, 386, 3005, 64, 895, 2177, 478, 2581} \\
65 & \texttt{346, 2741, 386, 3005, 64, 895, 2113, 382, 2693} \\
66 & \texttt{346, 2741, 386, 2941, 32, 1019, 2081, 506, 2581} \\
67 & \texttt{346, 2741, 386, 2941, 32, 1019, 2065, 494, 2693} \\
68 & \texttt{346, 2741, 386, 2941, 32, 1019, 2065, 478, 2581} \\
69 & \texttt{346, 2741, 386, 2941, 32, 1015, 2053, 506, 2581} \\
70 & \texttt{346, 2741, 386, 2941, 16, 1007, 2177, 494, 2693} \\
71 & \texttt{346, 2741, 386, 2941, 16, 1007, 2177, 478, 2581} \\
72 & \texttt{346, 2741, 386, 2941, 16, 1007, 2113, 382, 2693} \\
73 & \texttt{346, 2741, 386, 2941, 16, 991, 2081, 506, 2581} \\
74 & \texttt{346, 2741, 386, 2941, 16, 991, 2065, 494, 2693} \\
75 & \texttt{346, 2741, 386, 2941, 16, 991, 2065, 478, 2581} \\
76 & \texttt{346, 2741, 322, 2813, 512, 959, 2561, 382, 2693} \\
77 & \texttt{346, 2741, 322, 2813, 512, 895, 2177, 494, 2693} \\
78 & \texttt{346, 2741, 322, 2813, 512, 895, 2177, 478, 2581} \\
79 & \texttt{346, 2741, 322, 2813, 512, 895, 2113, 382, 2693} \\
80 & \texttt{346, 2741, 322, 2813, 256, 511, 2561, 382, 2693} \\
81 & \texttt{346, 2741, 322, 2557, 128, 1007, 2177, 494, 2693} \\
82 & \texttt{346, 2741, 322, 2557, 128, 1007, 2177, 478, 2581} \\
83 & \texttt{346, 2741, 322, 2557, 128, 1007, 2113, 382, 2693} \\
84 & \texttt{346, 2741, 322, 2557, 128, 991, 2081, 506, 2581} \\
85 & \texttt{346, 2741, 322, 2557, 128, 991, 2065, 494, 2693} \\
86 & \texttt{346, 2741, 322, 2557, 128, 991, 2065, 478, 2581} \\
87 & \texttt{346, 2741, 322, 2557, 64, 959, 2561, 382, 2693} \\
88 & \texttt{346, 2741, 322, 2557, 64, 895, 2177, 494, 2693} \\
89 & \texttt{346, 2741, 322, 2557, 64, 895, 2177, 478, 2581} \\
90 & \texttt{346, 2741, 322, 2557, 64, 895, 2113, 382, 2693} \\
91 & \texttt{346, 2677, 290, 3053, 32, 1019, 2081, 506, 2581} \\
92 & \texttt{346, 2677, 290, 3053, 32, 1019, 2065, 494, 2693} \\
93 & \texttt{346, 2677, 290, 3053, 32, 1019, 2065, 478, 2581} \\
94 & \texttt{346, 2677, 290, 3053, 32, 1015, 2053, 506, 2581} \\
95 & \texttt{346, 2677, 290, 3053, 16, 1007, 2177, 494, 2693} \\
\end{tabular}
\end{center}

\begin{center}
\footnotesize
\begin{tabular}{c|l}
$l$ & masks \\ \hline
96 & \texttt{346, 2677, 290, 3053, 16, 1007, 2177, 478, 2581} \\
97 & \texttt{346, 2677, 290, 3053, 16, 1007, 2113, 382, 2693} \\
98 & \texttt{346, 2677, 290, 3053, 16, 991, 2081, 506, 2581} \\
99 & \texttt{346, 2677, 290, 3053, 16, 991, 2065, 494, 2693} \\
100 & \texttt{346, 2677, 290, 3053, 16, 991, 2065, 478, 2581} \\
101 & \texttt{346, 2677, 290, 3037, 8, 1022, 2053, 506, 2581} \\
102 & \texttt{346, 2677, 290, 3037, 4, 1019, 2081, 506, 2581} \\
103 & \texttt{346, 2677, 290, 3037, 4, 1019, 2065, 494, 2693} \\
104 & \texttt{346, 2677, 290, 3037, 4, 1019, 2065, 478, 2581} \\
105 & \texttt{346, 2677, 290, 3037, 4, 1015, 2053, 506, 2581} \\
106 & \texttt{346, 2677, 274, 3005, 128, 1007, 2177, 494, 2693} \\
107 & \texttt{346, 2677, 274, 3005, 128, 1007, 2177, 478, 2581} \\
108 & \texttt{346, 2677, 274, 3005, 128, 1007, 2113, 382, 2693} \\
109 & \texttt{346, 2677, 274, 3005, 128, 991, 2081, 506, 2581} \\
110 & \texttt{346, 2677, 274, 3005, 128, 991, 2065, 494, 2693} \\
111 & \texttt{346, 2677, 274, 3005, 128, 991, 2065, 478, 2581} \\
112 & \texttt{346, 2677, 274, 3005, 64, 959, 2561, 382, 2693} \\
113 & \texttt{346, 2677, 274, 3005, 64, 895, 2177, 494, 2693} \\
114 & \texttt{346, 2677, 274, 3005, 64, 895, 2177, 478, 2581} \\
115 & \texttt{346, 2677, 274, 3005, 64, 895, 2113, 382, 2693} \\
116 & \texttt{346, 2677, 274, 2941, 32, 1019, 2081, 506, 2581} \\
117 & \texttt{346, 2677, 274, 2941, 32, 1019, 2065, 494, 2693} \\
118 & \texttt{346, 2677, 274, 2941, 32, 1019, 2065, 478, 2581} \\
119 & \texttt{346, 2677, 274, 2941, 32, 1015, 2053, 506, 2581} \\
120 & \texttt{346, 2677, 274, 2941, 16, 1007, 2177, 494, 2693} \\
121 & \texttt{346, 2677, 274, 2941, 16, 1007, 2177, 478, 2581} \\
122 & \texttt{346, 2677, 274, 2941, 16, 1007, 2113, 382, 2693} \\
123 & \texttt{346, 2677, 274, 2941, 16, 991, 2081, 506, 2581} \\
124 & \texttt{346, 2677, 274, 2941, 16, 991, 2065, 494, 2693} \\
125 & \texttt{346, 2677, 274, 2941, 16, 991, 2065, 478, 2581} \\
\end{tabular}
\end{center}

\begin{center}
\footnotesize
\begin{tabular}{c|l}
$l$ & masks \\ \hline
B ($126$) & \texttt{346, 2741, 322, 2813, 256, 767, 1, 1022, 2053, 506, 2581} \\
\end{tabular}
\end{center}

\section*{Acknowledgments}
This note and the accompanying Lean formalization were prepared with
the assistance of Claude (Anthropic), an AI system, under the
author's direction.


\begin{thebibliography}{9}
\bibitem{beluhov}
N.~Beluhov, \emph{Leaper Tours}, Advances in Combinatorics
2022:4 (2022), 32 pp. arXiv:2104.13017.
\url{https://doi.org/10.19086/aic.2022.4}.

\bibitem{conj3note}
Y.~Liu, \emph{Beluhov's Conjecture 3 on unique tours of projection
graphs: existence and uniqueness for every even $\alpha$}, preprint,
Zenodo, 2026, version~3. Record
\url{https://doi.org/10.5281/zenodo.25386292}; all versions
\url{https://doi.org/10.5281/zenodo.25311301}.

\bibitem{countnote}
Y.~Liu, \emph{Counting tours of Beluhov's projection graphs for
$\alpha=2$ and $2r<d$}, preprint, Zenodo, 2026. All versions
\url{https://doi.org/10.5281/zenodo.25390954}.

\bibitem{lean}
L.~de Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and
programming language}, in \emph{Automated Deduction, CADE 28},
Lecture Notes in Computer Science 12699, Springer, 2021,
pp.~625--635. \url{https://doi.org/10.1007/978-3-030-79876-5_37}.

\bibitem{mathlib}
The Mathlib Community, \emph{The Lean mathematical library}, in
\emph{Proceedings of the 9th ACM SIGPLAN International Conference
on Certified Programs and Proofs (CPP 2020)}, ACM, 2020,
pp.~367--381. \url{https://doi.org/10.1145/3372885.3373824}.
\end{thebibliography}
\end{document}